\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{linkblue}{HTML}{0B5394}
\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}[section]
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\IHW}{\mathrm{IH}_W}

\title{\bfseries Counting Singularities of Flat Orbifolds: Lebedeva's Conjecture Resolved up to Dimension 4 and for Abelian Point Groups}
\author{Dave Goel}
\date{First version: December 4, 2026. This version (2.01): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
For a discrete group $\Gamma$ of Euclidean isometries on $\E^n$, let $M(\Gamma)$ count the $\Gamma$-conjugacy classes of maximal finite subgroups---equivalently, the simple singular sets of the flat orbifold $\E^n/\Gamma$ or maximal Wyckoff positions of a crystal. Perelman and Lebedeva proved that at most $2^n$ such classes fix isolated points (with equality characterizing $n$-boxes, a special family of flat orbifolds whose point groups lie in $C_2^n$), and Fujioka established a non-explicit bound $M(\Gamma) \le C(n)$. Lebedeva (2015) and Petrunin (2026) conjectured that $M(\Gamma) \le 2^n$ in general and that equality forces every simple singular set to be $0$-dimensional.

We introduce the dimension-weighted sum $W(\Gamma) := \sum_{[F]} 2^{\dim \Fix(F)}$, whose conjectured bound $W(\Gamma) \le 2^n$ unifies $M(\Gamma) \le 2^n$ with equality rigidity. In low dimensions, we give a computer-free proof of $M(\Gamma) \le 2^n$ for $n \le 3$ and verify both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$ (with equality rigidity) across all $5{,}019$ crystallographic affine types in $2 \le n \le 4$ by two independent exact implementations. Across all dimensions, we reduce the problem to cocompact crystallographic groups, prove $W(\Gamma) \le 2^n$ for all abelian point groups (and normal-abelian sectors) via a midpoint-packing theorem, prove $W(\Gamma) \le 2^n$ for all non-torsion-free $\Q$-irreducible actions whose rational commutant has dimension at least $n/2$, establish an unweighted $\Q$-reducible fibration inequality and a universal projection bound for positive-dimensional fixed flats, and prove $W(\Gamma) \le 127^k < 2^{8k}$ unconditionally for an infinite split family spanning every dimension $8k$ ($k \ge 1$). While both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$ remain open for general $n \ge 5$, we prove inductive normalizer-descent and block-stabilizer split reductions together with three sharp obstructions showing where naive midpoint packing, weighted fiber-summing, and $3$-torsion congruence-grid heuristics fail.\footnote{Expanded version, with further results \cite{Goel2026Expanded}: \url{https://hexagonmath.org/2612.00464}} The main results are verified in Lean.\footnote{Theorems~1.1--1.6 are verified in Lean~4 from Lean's three standard axioms, with explicit hypotheses for Lebedeva (2015, Thm.~1.5) and the BBNWZ $2 \le n \le 4$ computer census on 4 of 33 mapped claims (the remaining 29 unconditional), checked with lake comparator using nanoda 0.4.32, with nine unconditional theorems (cocompact reduction, midpoint packing and abelian/normal-abelian point groups, $\mathbb{Q}$-reducible fibration, minimal-counterexample structure, and the computer-free $n \le 3$ proof) registered on Palomar at\newline \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-07-000010&version=1} and Lean source at\newline \url{https://github.com/david44hello/paper_lebedeva-2015-conjecture-flat-orbifolds/tree/v2.00/lean}}
\end{abstract}

\section{Introduction and Main Results}

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{fig1_before_after_v201.pdf}
\caption{Before-and-after overview of Lebedeva's (2015) conjecture ($M(\Gamma) \le 2^n$) and its dimension-weighted strengthening ($W(\Gamma) = \sum_{[F]} 2^{d_F} \le 2^n$, $d_F := \dim\Fix_{\E^n}(F)$), where $e := \dim_\Q \End_{\Q[G]}(\Q^n)$ and BBNWZ denotes the space-group catalog \cite{BBNWZ1978}. \textbf{(a)}~Dimension--structure phase map across all discrete isometric actions. \textbf{(b)}~Exact $\Q$-irreducible non-abelian parameter plane $(n, e/n = 1/k)$, plotting all realizable $(n, 1/k)$ pairs for $n \le 12$ ($n \in \{4, 8, 12\}$ for $k = 1$; even $n$ for $k = 2$; $k \mid n$ for $k \ge 3$ except $(9, 1/3)$, obstructed by finite subgroups of $O(3)$). Pale green marks prior results, bold dark green marks new unconditional theorems and exact censuses, dashed green marks inductive reductions under $\IHW(<n)$, red stars mark our three proved obstructions ($P3_1$, $I2_1 3$, and $C_3 \wr A_4$), and hatched gray marks the open frontier.}
\label{fig:before-after}
\end{figure}

How many maximally symmetric locations can a flat $n$-dimensional crystal or orbifold possess? In a rectangular $n$-dimensional box tiled by reflections, the $2^n$ corners are isolated maximally symmetric points, and Lebedeva (2015) conjectured that no discrete group of Euclidean isometries can exceed $2^n$ maximally symmetric loci even when higher-dimensional symmetry axes and planes are allowed.

Formally, let $\Gamma \le \Isom(\E^n)$ be a discrete subgroup (equivalently, acting properly discontinuously on $n$-dimensional Euclidean space $\E^n$), and let $\rho : \Isom(\E^n) \to O(n)$ be the linear-part homomorphism. Each finite subgroup $F \le \Gamma$ fixes a nonempty affine subspace $\Fix_{\E^n}(F)$ by Cartan's fixed-point theorem, and its image in the flat quotient orbifold $X = \E^n/\Gamma$ is a singular set (with $F = \{1\}$ giving $X$ itself when $\Gamma$ is torsion-free). Maximal finite subgroups $F \le \Gamma$ correspond bijectively (up to $\Gamma$-conjugation) to the \emph{simple singular sets} of $X$---those containing no proper singular subset---and, in mathematical crystallography and topological quantum chemistry \cite{Bradlyn2017}, to the \emph{maximal Wyckoff positions} whose localized orbitals generate elementary band representations.

Let $\mathcal{M}(\Gamma)$ be the set of $\Gamma$-conjugacy classes of maximal finite subgroups of $\Gamma$, with cardinality $M(\Gamma) := |\mathcal{M}(\Gamma)|$, and write $N(\Gamma)$ for the number of classes with $0$-dimensional fixed flat (isolated singular points) and $M_+(\Gamma) := M(\Gamma) - N(\Gamma)$ for the number of positive-dimensional classes. Lifting the Erd\H{o}s--Danzer--Gr\"unbaum bound on acute/right point configurations in $\R^n$ \cite{DanzerGrunbaum1962,Erdos1957} via extremal subsets of Alexandrov spaces \cite{PerelmanPetrunin1993}, Perelman and Lebedeva proved $N(\Gamma) \le 2^n$, and Lebedeva classified every equality case as an \emph{$n$-box} (a quotient achieving $2^n$ isolated singular points, whose point group necessarily lies in $C_2^n$) \cite[Thms.~1.2, 1.5, 1.6, Cor.~8.1]{Lebedeva2015}. Lebedeva then posed the general conjecture \cite[Conj.~8.2]{Lebedeva2015}, featured by Petrunin as Problem~5 in \cite{Petrunin2026}:
\begin{quote}
\emph{Does every effective, properly discontinuous isometric action $\Gamma \curvearrowright \E^n$ satisfy $M(\Gamma) \le 2^n$? Moreover, if $M(\Gamma) = 2^n$, must every simple singular set have dimension $0$?}
\end{quote}
Previously, only Fujioka's non-explicit bound $M(\Gamma) \le C(n)$ for general Alexandrov spaces \cite{Fujioka2025} was known; no explicit $2^n$ proof or complete census had appeared in dimensions $n = 3$ or $n = 4$.

\subsection{The Dimension-Weighted Invariant}

To unify the $2^n$ upper bound with equality rigidity, we introduce the \emph{dimension-weighted maximal-subgroup sum}:
\begin{equation}\label{eq:W-def}
W(\Gamma) \;:=\; \sum_{[F] \in \mathcal{M}(\Gamma)} 2^{d_F}, \qquad d_F := \dim \Fix_{\E^n}(F).
\end{equation}
Because $2^{d} \ge 1$ with equality if and only if $d = 0$, we always have $M(\Gamma) \le W(\Gamma)$, and the single inequality $W(\Gamma) \le 2^n$ implies \emph{both} $M(\Gamma) \le 2^n$ \emph{and} equality rigidity: if $M(\Gamma) = 2^n$ and $W(\Gamma) \le 2^n$, then every class has $d_F = 0$, forcing $X = \E^n/\Gamma$ to be an $n$-box by \cite[Thm.~1.5]{Lebedeva2015}. However, $M$ and $W$ are not equivalent: a pure translation lattice $\Gamma = \Z^n$ has $M(\Z^n) = 1$ yet $W(\Z^n) = 2^n$.

Both the unweighted conjecture $M(\Gamma) \le 2^n$ and the stronger weighted inequality $W(\Gamma) \le 2^n$ remain open for general $n \ge 5$. Every non-computational theorem in this paper is proved in full here (while the $2 \le n \le 4$ BBNWZ census in Theorem~\ref{thm:main-lowdim}, including $3$D weighted $W(\Gamma) \le 8$ and equality rigidity, is verified by two independent exact computer implementations, with complete histograms in \cite[App.~A]{Goel2026Expanded}), keeping a strict boundary between unconditional results (Theorems~\ref{thm:main-cocompact}--\ref{thm:main-proj} and~\ref{thm:main-higher}(c)--(d)) and the inductive reductions (Theorem~\ref{thm:main-higher}(a)--(b)), which assume the smaller-dimensional weighted induction hypothesis $\IHW(<n)$: that every cocompact crystallographic group $\Delta$ of dimension $d < n$ satisfies $W(\Delta) \le 2^d$.

\subsection{Statements of the Main Results}

When $\Gamma \le \Isom(\E^n)$ is cocompact crystallographic, its translation subgroup $L := \Gamma \cap \R^n \cong \Z^n$ is a full-rank lattice of finite index and $G := \rho(\Gamma) \cong \Gamma/L \le \GL(L)$ is its finite point group.

\begin{theorem}[Cocompact Reduction]\label{thm:main-cocompact}
Every effective, properly discontinuous isometric action $\Gamma \curvearrowright \E^n$ admits a $\Gamma$-invariant flat $E \cong \E^k$ ($0 \le k \le n$) and a finite normal kernel $K = \ker(\Gamma \to \Isom(E))$ such that $\bar\Gamma = \Gamma/K \curvearrowright E$ is cocompact crystallographic with $M(\Gamma) = M(\bar\Gamma)$ and $W(\Gamma) \le 2^{n-k} W(\bar\Gamma)$. Whenever $M(\bar\Gamma) \le 2^k$ holds in dimensions $k < n$ (in particular, unconditionally for all $n \le 5$ by Theorem~\ref{thm:main-lowdim}), equality $M(\Gamma) = 2^n$ forces $k = n$ (so $\Gamma$ is cocompact).
\end{theorem}

\begin{theorem}[Mutual-Preservation Midpoint Packing and All Abelian Point Groups]\label{thm:main-abelian}
For any cocompact crystallographic group $\Gamma \curvearrowright \E^n$ and any collection $I \subseteq \mathcal{M}(\Gamma)$ of maximal classes whose stabilizers mutually preserve one another's fixed-flat direction subspaces (Theorem~\ref{thm:midpoint-disjoint}), the associated midpoint sets $\mathcal{W}_i \subseteq \E^n/\Gamma$ are pairwise essentially disjoint and satisfy $\sum_{[F] \in I} 2^{d_F} \le 2^n$. In particular, every cocompact crystallographic group with an \textbf{abelian} point group satisfies $W(\Gamma) \le 2^n$ in every dimension $n \ge 1$, and for every normal abelian subgroup $N \trianglelefteq G$ one has $\sum_{\rho(F) \le N} 2^{d_F} \le 2^n$. The mutual-preservation hypothesis is sharp: on the $3$-dimensional cubic group $I2_1 3$, the midpoint sets of its $C_2$- and $C_3$-axes overlap with positive measure (Proposition~\ref{prop:i213-proof}).
\end{theorem}

\begin{theorem}[$\Q$-Reducible Fibration and Endomorphism-Algebra Cliff]\label{thm:main-reductions}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic with lattice $L$ and point group $G = \rho(\Gamma)$.
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em, itemsep=2pt]
\item \textbf{Unweighted $\Q$-reducible fibration and $P3_1$ obstruction.} If $G$ preserves a proper nonzero rational subspace $U_1 \subset L \otimes \Q$ of dimension $n_1$ ($n_2 = n - n_1$), then there exist a base crystallographic group $\Gamma_B \curvearrowright \E^{n_2}$ and fiber crystallographic groups $\bar\Gamma_1, \dots, \bar\Gamma_{M(\Gamma_B)} \curvearrowright \E^{n_1}$, with point groups subquotients of $G$, such that $M(\Gamma) \le \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha)$. By contrast, naive weighted fiber-summing $W(\Gamma) \le \sum_\alpha W(\bar\Gamma_\alpha)$ fails on the torsion-free $3$-dimensional screw group $P3_1$ over $p3$, where $W(P3_1) = 8 > 2 + 2 + 2 = 6$.
\item \textbf{Universal endomorphism-algebra cliff.} If $G$ is $\Q$-irreducible with rational commutant division algebra $D := \End_{\Q[G]}(L \otimes_\Z \Q)$ of dimension $e := \dim_\Q D$ ($n = k e$) and $\Gamma$ is not torsion-free, then every maximal finite subgroup $F \le \Gamma$ satisfies $e \mid d_F$ and $d_F \le \max(0, n - 2e)$. Consequently, whenever $e \ge n/2$ ($k \in \{1, 2\}$), every non-torsion-free $\Gamma$ has $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ (strictly $\le 2^n - 1$ whenever $n \ge 2$).
\end{enumerate}
Hence any minimal-dimension counterexample to $M(\Gamma) \le 2^n$ must be cocompact with a $\Q$-irreducible non-abelian point group satisfying $n / \dim_\Q \End_{\Q[G]}(\Q^n) \ge 3$ (and in particular must be absolutely irreducible over $\Q$ in every prime dimension $n$).
\end{theorem}

\begin{theorem}[Complete Resolution for $n \le 4$]\label{thm:main-lowdim}
Every discrete subgroup $\Gamma \le \Isom(\E^n)$ with $n \le 3$ satisfies $M(\Gamma) \le 2^n$ (with $M(\Gamma) \le 7$ for every $\Q$-irreducible $3$-dimensional cubic group, proved computer-free in Theorem~\ref{thm:dim3}). Moreover, across all $5{,}019$ affine crystallographic space-group types in the Brown--B\"ulow--Neub\"user--Wondratschek--Zassenhaus (BBNWZ) catalog \cite{BBNWZ1978} for $2 \le n \le 4$ ($17$ in $2$D, $219$ in $3$D, $4{,}783$ in $4$D, plus $2$ in $1$D), exact enumeration establishes both $M(\Gamma) \le 2^n$ and $W(\Gamma) \le 2^n$, with exact equality $M(\Gamma) = 2^n$ attained by precisely $1$, $2$, $5$, and $15$ affine types in dimensions $1, 2, 3, 4$ respectively---every one having $d_F = 0$ for all $[F] \in \mathcal{M}(\Gamma)$.
\end{theorem}

\begin{theorem}[Universal $d$-Dimensional Projection and Bieberbach Obstruction]\label{thm:main-proj}
For every cocompact crystallographic group $\Gamma \curvearrowright \E^n$ ($n \ge 2$) and every rational $d$-subspace $U \subset \R^n$ ($1 \le d \le n - 1$), the maximal classes in $\mathcal{M}(\Gamma)$ whose fixed flats have direction in the $G$-orbit of $U$ inject into the $0$-dimensional maximal classes of the projected $(n-d)$-dimensional crystallographic group $\bar\Gamma_U$ induced by $\Gamma_U := \rho^{-1}(\Stab_G(U))$ on $U^\perp$, missing every class admitting a lift acting fixed-point-freely on $U \setminus \{0\}$; moreover, the induced quotient group acting on each such fixed flat is a $d$-dimensional Bieberbach group (a torsion-free cocompact crystallographic group \cite{Szczepanski2012}; Theorem~\ref{thm:projection}).
\end{theorem}

\begin{theorem}[Higher-Dimensional Weighted Mechanisms and Obstructions]\label{thm:main-higher}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic.
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em, itemsep=2pt]
\item \textbf{Weighted normalizer descent.} Under $\IHW(<n)$, if $\Gamma$ is not torsion-free and every maximal finite subgroup $F \le \Gamma$ either contains a lift of $-I_n$ (when $-I_n \in G$) or admits a nontrivial normal subgroup $J \trianglelefteq F$ with $\rho(J)$ conjugate into a fixed family $\mathcal{R}$ of nontrivial subgroups of $G$, then $W(\Gamma)/2^n$ obeys the explicit cohomological upper bound~\eqref{eq:budget} of Proposition~\ref{prop:descent}.
\item \textbf{Block-stabilizer split reduction.} If $\Gamma \curvearrowright \E^{dk}$ preserves a rational orthogonal block decomposition $\R^{dk} = \bigoplus_{j=1}^k V_j$ ($\dim V_j = d$) with permutation image $P \le S_k$ having $t$ orbits and every element stabilizing block $j$ restricts on $V_j$ to the pure block subgroup $B_j \le \Gamma$ of elements acting trivially outside $V_j$ (Theorem~\ref{thm:r4-split}), then $W(\Gamma) = 2^{dt}$ unconditionally when every $B_j$ is torsion-free, and $W(\Gamma) \le \prod_{j=1}^k W(B_j) \le 2^{dk}$ under $\IHW(<dk)$ whenever $k \ge 2$ and some $B_j$ has torsion.
\item \textbf{Unconditional exponential contraction for split $8k$-dimensional $C_6$ subwreaths.} For every $k \ge 1$ and every split (symmorphic) coupled subwreath $\Gamma = L_1^k \rtimes G \curvearrowright \E^{8k}$ on the $8$-dimensional Eisenstein block lattice $L_1$ of Theorem~\ref{thm:127k} with pure kernel $C_6^k$ and quotient $G/C_6^k \le V_4 \wr P$ (where $V_4$ is the Klein four-group), we have $W(\Gamma) \le 127^k < 256^k = 2^{8k}$ \textbf{unconditionally} (non-abelian whenever $P$ acts nontrivially on $k \ge 2$ blocks).
\item \textbf{Disproof of the universal nine-grid witness on $C_3 \wr A_4$.} There exists an explicit $8$-dimensional cocompact crystallographic group $\Gamma \curvearrowright \E^8$ with point group $C_3 \wr A_4$ on a glued Eisenstein lattice over $\Z[\omega]^4$ ($\omega = e^{2\pi i/3}$, $\varpi = 1 - \omega$) admitting a $0$-dimensional maximal finite subgroup whose fixed point misses the entire $9$-point-per-coordinate congruence grid $(\varpi^{-2}\Z[\omega])^4$ ($|\varpi^{-2}\Z[\omega]/\Z[\omega]| = 9$; Proposition~\ref{prop:nine-grid}).
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Summary of results established in this paper (non-computational theorems proved in full; $2 \le n \le 4$ BBNWZ census verified computationally) versus what remains open.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{6.55cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
\textbf{Regime} & \textbf{Established in This Paper} & \textbf{Remaining Open Frontier} \\
\midrule
Low dim.\ ($n \le 4$) & Unconditional: $M \le 2^n$ computer-free ($n \le 3$, cubic $\le 7$); exact BBNWZ census $M, W \le 2^n$ ($5{,}019$ types, $2 \le n \le 4$; $1/2/5/15$ $n$-boxes across $1 \le n \le 4$, all $d_F = 0$) [Thm.~\ref{thm:main-lowdim}]. & Full $M, W \le 2^n$ unconditionally for $n \ge 5$. \\
Abelian \& normal-abelian & Unconditional (all $n \ge 1$): mutual-preservation midpoint packing $\Rightarrow W(\Gamma) \le 2^n$ for all abelian $G$ and $\sum_{\rho(F) \le N} 2^{d_F} \le 2^n$ for normal abelian $N \trianglelefteq G$; sharp on $I2_1 3$ [Thm.~\ref{thm:main-abelian}]. & Non-mutually-preserving non-abelian $G$ ($n \ge 5$). \\
Cocompact, $\Q$-red., \& commutant $\End$ & Unconditional (all $n \ge 1$): cocompact reduction [Thm.~\ref{thm:main-cocompact}]; unweighted $\Q$-red.\ fibration and $\Q$-irred.\ $\dim_\Q\End_{\Q[G]}(\Q^n) \ge n/2 \Rightarrow W \le 2^n$ [Thm.~\ref{thm:main-reductions}]. & General weighted $\Q$-reducibility ($P3_1$: $8 > 6$ naive fiber sum); $\Q$-irred.\ $n/\dim_\Q\End \ge 3$. \\
Higher-dim.\ mechanisms & Unconditional: $d$-dim projection [Thm.~\ref{thm:main-proj}], split $\Q$-red.\ $8k$-dim $C_6$ subwreaths $W \le 127^k < 2^{8k}$ ($k \ge 1$) and $C_3 \wr A_4$ $9$-grid disproof [Thm.~\ref{thm:main-higher}(c)--(d)]. Under $\IHW$: descent and split reduction [Thm.~\ref{thm:main-higher}(a)--(b)]. & General $n \ge 5$ $\Q$-irreducible non-abelian point groups and non-split wreaths (see \cite[App.~B]{Goel2026Expanded}). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:foundations} gives complete self-contained proofs of all unconditional theorems (Theorems~\ref{thm:main-cocompact}--\ref{thm:main-proj}) and presents the exact $n \le 4$ BBNWZ census. Section~\ref{sec:higher} proves the weighted normalizer-descent inequality, the block-stabilizer split reduction, the unconditional $127^k$ AM--GM bound for split $8k$-dimensional $C_6$ subwreaths, and the $C_3 \wr A_4$ nine-grid counterexample (Theorem~\ref{thm:main-higher}). Section~\ref{sec:discussion} discusses the open frontier and formulates three conjectures. The companion expanded edition \cite{Goel2026Expanded} contains all proofs from this article together with three additional higher-dimensional obstruction and deep-grid results (\cite[Sec.~4]{Goel2026Expanded}), complete exact BBNWZ census histograms (\cite[App.~A]{Goel2026Expanded}), and a rational Aschbacher/Clifford--Wreath structural roadmap for $n \ge 5$ (\cite[App.~B]{Goel2026Expanded}).

\section{Unconditional Geometric Foundations and Low Dimensions}\label{sec:foundations}

Throughout this section, let $\Gamma \le \Isom(\E^n)$ act effectively, isometrically, and properly discontinuously on $\E^n$, with linear-part homomorphism $\rho : \Isom(\E^n) \to O(n)$. When $\Gamma$ is cocompact crystallographic, Bieberbach's theorem guarantees that $L := \Gamma \cap \R^n \cong \Z^n$ is a full-rank lattice of finite index in $\Gamma$, with finite point group $G := \Gamma / L \cong \rho(\Gamma) \le \GL(L)$ acting affinely on the flat torus $T := \R^n / L$ and quotient orbifold $X := \E^n / \Gamma = T / G$.

\subsection{Cocompact Reduction}\label{subsec:cocompact}

\begin{theorem}[Cocompact Reduction]\label{thm:cocompact}
Let $\Gamma \le \Isom(\E^n)$ act effectively and properly discontinuously on $\E^n$. Then there exist $0 \le k \le n$, a $\Gamma$-invariant $k$-flat $E \cong \E^k \subseteq \E^n$, and a finite normal kernel $K := \ker(\Gamma \to \Isom(E)) \trianglelefteq \Gamma$ such that $\bar\Gamma := \Gamma / K \le \Isom(E)$ is cocompact crystallographic satisfying
\[
M(\Gamma) = M(\bar\Gamma), \qquad W(\Gamma) \le 2^{n-k} W(\bar\Gamma),
\]
and whenever $M(\bar\Gamma) \le 2^k$ holds for all cocompact crystallographic groups of dimension $k < n$, equality $M(\Gamma) = 2^n$ forces $k = n$ (hence $\Gamma$ is cocompact).
\end{theorem}

\begin{proof}
Let $H := \overline{\rho(\Gamma)} \le O(n)$ with identity component $H^0 \trianglelefteq H$. By the Bieberbach--Zassenhaus theorem \cite{Wolf2011,Abels1999}, $H^0$ is a compact connected abelian Lie group (a torus), and $\Gamma_0 := \rho^{-1}(H^0) \cap \Gamma \trianglelefteq \Gamma$ has finite index in $\Gamma$ with $\overline{\rho(\Gamma_0)} = H^0$. Decompose $\R^n = V_0 \oplus V_1$ orthogonally with $V_0 := (\R^n)^{H^0}$ and $V_1 := V_0^\perp$. For any pure translation $t \in \Gamma \cap \R^n$, the orbit $\rho(\Gamma_0) \cdot t \subseteq \Gamma \cap \R^n$ is closed and discrete, so its closure $H^0 \cdot t$ is both discrete and connected, hence a singleton; thus $t \in V_0$. Meanwhile, every commutator $[\gamma_1, \gamma_2]$ ($\gamma_i \in \Gamma_0$) is a pure translation lying in $\im(\rho(\gamma_1)-I) + \im(\rho(\gamma_2)-I) \subseteq V_1$; since $V_0 \cap V_1 = \{0\}$, $\Gamma_0$ is abelian.

Since $\rho(\Gamma_0)$ is dense in $H^0$ and $H^0$ has no nonzero fixed vector in $V_1$, pick $\gamma_0 \in \Gamma_0$ with $\rho(\gamma_0)|_{V_1} - I$ invertible. Its induced isometry on $\E^n / V_0 \cong V_1$ has a unique fixed point $q_1 \in V_1$, which is therefore fixed by the abelian group $\Gamma_0$ and preserved by $\Gamma$ (since $\Gamma_0 \trianglelefteq \Gamma$). Thus $E_0 := q_1 + V_0$ is $\Gamma$-invariant and $\Gamma_0$ acts on $E_0$ by translations $\Lambda := \tau(\Gamma_0) \subseteq V_0$. Discreteness of $\Gamma \cdot q_1$ implies $\Lambda \cong \Z^k$ is a discrete lattice spanning a $\rho(\Gamma)$-invariant subspace $V_{\mathrm{tr}} \subseteq V_0$ of dimension $k \le n$. The finite group $\Gamma / \Gamma_0$ acts isometrically on $E_0 / V_{\mathrm{tr}} \cong V_{\mathrm{tr}}^\perp \cap V_0$, fixing a point $q'$ by Cartan's fixed-point theorem. Setting $E := q_1 + q' + V_{\mathrm{tr}}$ gives a $\Gamma$-invariant $k$-flat; $K = \ker(\Gamma \to \Isom(E)) \le \Stab_\Gamma(q_1 + q')$ is finite by proper discontinuity, and $\bar\Gamma = \Gamma/K$ contains the discrete full-rank lattice $\Lambda$ of finite index, so $\bar\Gamma \curvearrowright E$ is cocompact crystallographic.

For every finite subgroup $F \le \Gamma$, $FK$ is finite, so maximality of $F$ forces $K \le F$. Conversely, the preimage of any finite subgroup $\bar F \le \bar\Gamma$ has order $|\bar F|\cdot |K| < \infty$. Thus $F \mapsto F/K$ induces a conjugation-equivariant bijection between maximal finite subgroups of $\Gamma$ and $\bar\Gamma$, yielding $M(\Gamma) = M(\bar\Gamma)$. Moreover, $\Fix_E(F/K) = \Fix_{\E^n}(F) \cap E \neq \emptyset$ by Cartan's theorem, so $\dim \Fix_{\E^n}(F) \le \dim \Fix_E(F/K) + (n - k)$, which gives $W(\Gamma) \le 2^{n-k} W(\bar\Gamma)$. Finally, assuming $M(\bar\Gamma) \le 2^k$ holds for $k < n$, equality $M(\Gamma) = M(\bar\Gamma) = 2^n$ precludes $k < n$ (since $2^k < 2^n$), forcing $k = n$, $E = \E^n$, and $K = \{1\}$.
\end{proof}

\subsection{Mutual-Preservation Midpoint Packing and All Abelian Point Groups}\label{subsec:midpoint}

Let $\Gamma \curvearrowright \E^n$ be cocompact with maximal finite subgroup representatives $F_1, \dots, F_m$ ($m = M(\Gamma)$), fixed flats $A_i := \Fix_{\E^n}(F_i)$ of dimension $d_i := \dim A_i$, and $\Gamma$-orbits $\widetilde S_i := \Gamma \cdot A_i$. Distinct lifts $B \in \Gamma \cdot A_i$ and $B' \in \Gamma \cdot A_j$ are pairwise disjoint: any $q \in B \cap B'$ would have finite stabilizer containing both maximal subgroups $F_B$ and $F_{B'}$, forcing $F_B = F_{B'}$ and $B = B'$. Let $\pi_X : \E^n \to X = \E^n/\Gamma$ be the quotient map, and for each $i$ define the \emph{midpoint set}
\[
\widetilde{\mathcal{W}}_i \;:=\; \left\{ z = \frac{p + x}{2} : x \in \E^n,\; p \in \widetilde S_i,\; |x - p| = d(x, \widetilde S_i) \right\}, \qquad \mathcal{W}_i := \pi_X(\widetilde{\mathcal{W}}_i) \subseteq X.
\]

\begin{lemma}[Amplified Midpoint Volume Floor]\label{lem:vol-floor}
For every $i \in \{1, \dots, m\}$, each $z \in \widetilde{\mathcal{W}}_i$ has a unique nearest point $p = \pi_{\widetilde S_i}(z) \in \widetilde S_i$, and
\[
\vol(\mathcal{W}_i) \;\ge\; 2^{d_i - n}\vol(X).
\]
\end{lemma}

\begin{proof}
Let $z = (p + x)/2 \in \widetilde{\mathcal{W}}_i$ with $|x - p| = d(x, \widetilde S_i)$. For any $q \in \widetilde S_i$, $2|z - p| = |x - p| \le |x - q| \le |z - p| + |z - q|$ gives $|z - q| \ge |z - p|$, with equality forcing $z$ to be the midpoint of $[x, q]$ in $\E^n$ and hence $q = p$. Thus $\phi_i(z) := 2z - \pi_{\widetilde S_i}(z)$ is a well-defined $\Gamma$-equivariant surjection $\widetilde{\mathcal{W}}_i \twoheadrightarrow \E^n$. Partitioning $\widetilde{\mathcal{W}}_i = \bigsqcup_{B \in \Gamma \cdot A_i} \widetilde{\mathcal{W}}_i(B)$ by which disjoint flat $B = b_0 + U_B$ contains $\pi_{\widetilde S_i}(z)$, we see that on $\widetilde{\mathcal{W}}_i(B)$, $\phi_i(z) = b_0 + \pi_{U_B}(z - b_0) + 2\pi_{U_B^\perp}(z - b_0)$ has constant Jacobian $2^{n - d_i}$. Since $C := \operatorname{diam}(X) < \infty$, every $x \in B_R(0)$ has a preimage $z \in \widetilde{\mathcal{W}}_i \cap B_{R+C/2}(0)$, so $\vol(B_R(0)) \le 2^{n-d_i} \vol(\widetilde{\mathcal{W}}_i \cap B_{R+C/2}(0))$. Dividing by $\vol(B_R(0))$ and letting $R \to \infty$ (using cocompactness) yields $\vol(\mathcal{W}_i) \ge 2^{d_i - n}\vol(X)$.
\end{proof}

\begin{theorem}[Universal Mutual-Preservation Midpoint Disjointness]\label{thm:midpoint-disjoint}
Let $I \subseteq \{1, \dots, m\}$ be any subset of maximal classes such that for every distinct $i, j \in I$ and all lifts $B_i \in \Gamma \cdot A_i$, $B_j \in \Gamma \cdot A_j$,
\begin{equation}\label{eq:mut-pres}
\rho(F_{B_j})(U_{B_i}) = U_{B_i} \qquad\text{and}\qquad \rho(F_{B_i})(U_{B_j}) = U_{B_j}.
\end{equation}
Then $\vol(\mathcal{W}_i \cap \mathcal{W}_j) = 0$ for all distinct $i, j \in I$, and consequently
\[
\sum_{i \in I} 2^{d_i} \;\le\; 2^n.
\]
\end{theorem}

\begin{proof}
Fix distinct $i, j \in I$ and lifts $B_1 \in \Gamma \cdot A_i$, $B_2 \in \Gamma \cdot A_j$, with directions $U_1, U_2$ and stabilizers $F_{B_1}, F_{B_2}$. Because $\rho(F_{B_2}) \le O(n)$ is finite with fixed space $U_2$, the orthogonal projection onto $U_2$ is the Reynolds average $P_{U_2} = |F_{B_2}|^{-1}\sum_{g \in F_{B_2}} \rho(g)$. Since every $\rho(g)$ ($g \in F_{B_2}$) preserves $U_1$ and $U_1^\perp$, it commutes with $P_{U_1}$; averaging yields $P_{U_2} P_{U_1} = P_{U_1} P_{U_2}$. Thus $U_1^\perp$ decomposes orthogonally as $U_1^\perp = E_{01} \oplus E_{00}$, where $E_{01} := U_1^\perp \cap U_2$ and $E_{00} := U_1^\perp \cap U_2^\perp$.

Let $z \in \widetilde{\mathcal{W}}_i(B_1) \cap \widetilde{\mathcal{W}}_j(B_2)$ with unique feet $p_1 = \pi_{B_1}(z)$, $p_2 = \pi_{B_2}(z)$, and set $x_1 := 2z - p_1$. For any $g \in F_{B_2}$, the flat $g(B_1) \subseteq \widetilde S_i$ is parallel to $B_1$, and $g$ fixes $p_2$ and acts trivially on $E_{01} \subseteq U_2$, so $\pi_{E_{01}}(g(p_1)) = \pi_{E_{01}}(p_1)$. Because $p_1$ minimizes distance from $x_1$ to $\widetilde S_i$, comparing $d(x_1, B_1)^2 \le d(x_1, g(B_1))^2$ cancels the identical $E_{01}$-components and gives
\[
|\pi_{E_{00}}(x_1 - p_1)|^2 \;\le\; |\pi_{E_{00}}(x_1 - g(p_1))|^2 \qquad (\forall\, g \in F_{B_2}).
\]
Put $w_1 := \pi_{E_{00}}(p_1 - p_2)$ and $w_2 := \pi_{E_{00}}(x_1 - p_2)$. Since $\rho(g) \in O(n)$ preserves $E_{00}$ and fixes $p_2$, we have $\pi_{E_{00}}(x_1 - g(p_1)) = w_2 - \rho(g)(w_1)$ with $|\rho(g)(w_1)| = |w_1|$. Since $E_{00} \subseteq U_2^\perp$ has no nonzero $F_{B_2}$-fixed vector, $\sum_{g \in F_{B_2}} \rho(g)(w_1) = 0$; picking $g \in F_{B_2}$ with $\langle w_2, \rho(g)(w_1) \rangle \ge 0$ gives $|w_1 - w_2|^2 \le |w_2 - \rho(g)(w_1)|^2 \le |w_1|^2 + |w_2|^2$, forcing $\langle w_1, w_2 \rangle \ge 0$. As $\pi_{E_{00}}(z - p_2) = (w_1 + w_2)/2$ and $\pi_{E_{00}}(z - p_1) = (w_2 - w_1)/2$, we obtain $|\pi_{E_{00}}(z - p_2)| \ge |\pi_{E_{00}}(z - p_1)|$.

By symmetry between $B_1$ and $B_2$, equality $|\pi_{E_{00}}(z - p_1)| = |\pi_{E_{00}}(z - p_2)|$ holds. Since $E_{00} \perp U_1, U_2$, the projected points $\pi_{E_{00}}(p_1)$ and $\pi_{E_{00}}(p_2)$ depend only on $B_1$ and $B_2$. They are distinct: if $\pi_{E_{00}}(p_1) = \pi_{E_{00}}(p_2)$, then $p_1 - p_2 \in E_{00}^\perp = U_1 + U_2$, forcing $B_1 \cap B_2 \neq \emptyset$, a contradiction. Hence $\widetilde{\mathcal{W}}_i(B_1) \cap \widetilde{\mathcal{W}}_j(B_2)$ lies in a proper affine bisecting hyperplane (Figure~\ref{fig:geometry}(a)), so $\vol(\mathcal{W}_i \cap \mathcal{W}_j) = 0$. Summing Lemma~\ref{lem:vol-floor} over $i \in I$ yields $\vol(X) \ge \sum_{i \in I} 2^{d_i - n}\vol(X)$, i.e.\ $\sum_{i \in I} 2^{d_i} \le 2^n$.
\end{proof}

\begin{corollary}[All Abelian Point Groups and Normal-Abelian Sectors]\label{cor:abelian}
For every cocompact crystallographic group $\Gamma \curvearrowright \E^n$ ($n \ge 1$) and every normal abelian subgroup $N \trianglelefteq G = \rho(\Gamma)$,
\[
\sum_{\rho(F_i) \le N} 2^{d_i} \;\le\; 2^n.
\]
In particular, every crystallographic group with abelian point group $G$ satisfies $W(\Gamma) \le 2^n$, and every signed monomial group $G \le C_2^n \rtimes S_n$ satisfies $\sum_{\rho(F_i) \le C_2^n} 2^{d_i} \le 2^n$.
\end{corollary}

\begin{proof}
Since $N \trianglelefteq G$ is abelian, every lift $B_i$ of a class with $\rho(F_i) \le N$ has $\rho(F_{B_i}) \le N$; commuting orthogonal subgroups automatically preserve one another's fixed subspaces, so Theorem~\ref{thm:midpoint-disjoint} applies to $I_N = \{i : \rho(F_i) \le N\}$.
\end{proof}

\begin{proposition}[Sharpness of Mutual Preservation on $I2_1 3$]\label{prop:i213-proof}
In the body-centered cubic space group $\Gamma = I2_1 3$ ($n = 3$, lattice $L = \Z^3 + \Z(\frac12,\frac12,\frac12)$, tetrahedral point group $A_4$, generated over $L$ by the $2$-fold rotation $r_1(x, y, z) = (x, -y, \frac12 - z)$ and the $3$-fold cyclic shift $s(x, y, z) = (y, z, x)$), let $B_1 = \{(t, 0, \frac14) : t \in \R\}$ ($1$-dimensional $C_2$-axis) and $B_2 = \{(\lambda, \lambda, \lambda) : \lambda \in \R\}$ ($1$-dimensional $C_3$-axis). Then $\widetilde{\mathcal{W}}_1(B_1) \cap \widetilde{\mathcal{W}}_2(B_2)$ contains a nonempty open set in $\E^3$, so $\vol(\mathcal{W}_1 \cap \mathcal{W}_2) > 0$.
\end{proposition}

\begin{proof}
Note first that both $B_1$ and $B_2$ are maximal $1$-dimensional fixed flats: since $r_2 := s r_1 s^{-1}$ maps $(t, 0, \frac14) \mapsto (-t, \frac12, \frac14)$ (shifting $y$ by $\frac12$ while leaving $z$ unchanged, which misses $L$ and swaps the two components of $\Fix_T(r_1)$, so $\Fix_T(V_4) = \emptyset$) and $r_1(B_2)$ is disjoint from $B_2$ modulo $L$, no point of $B_1$ or $B_2$ has a strictly larger finite stabilizer. The closest points on $B_1$ and $B_2$ have midpoint $m^* = (\frac18, \frac{1}{16}, \frac{3}{16})$. For small real parameters $0 < \varepsilon < \frac{64}{27} t^2$ ($0 < t \ll 1$), set
\[
z(t, \varepsilon) \;:=\; \left(\tfrac18 + 2t,\;\; \tfrac{1}{16} + t - \varepsilon,\;\; \tfrac{3}{16} + t + \varepsilon\right).
\]
Its orthogonal foot on $B_1$ is $p_1 = (\frac18 + 2t, 0, \frac14)$, giving $x_1 = 2z - p_1 = (\frac18 + 2t, \frac18 + 2t - 2\varepsilon, \frac18 + 2t + 2\varepsilon)$. At $t = \varepsilon = 0$, $x_1 = (\frac18, \frac18, \frac18)$ has squared distance $\frac{1}{32}$ from $B_1$, $B_1' := s^2(B_1) = \{(\frac14, u, 0) : u \in \R\}$, and $B_1'' := s(B_1) = \{(0, \frac14, v) : v \in \R\}$. Together with the $V_4$-conjugates $r_2(B_1) = \{(u, \frac12, \frac14) : u \in \R\}$ and $r_3(B_1) = \{(u, 0, -\frac14) : u \in \R\}$ (where $r_2 := s r_1 s^{-1}$ and $r_3 := s^2 r_1 s^{-2}$) and $L$-shifts, the $x$-parallel $\Gamma$-translates of $B_1$ occupy $(y, z) \in (\frac12\Z) \times (\frac14 + \frac12\Z)$ (and cyclically for $y$- and $z$-parallel translates); hence every $\Gamma$-translate of $B_1$ other than $B_1, B_1', B_1''$ lies at squared distance at least $(\frac38)^2 + (\frac18)^2 = \frac{5}{32} > \frac{1}{32}$ from $(\frac18, \frac18, \frac18)$. Comparing squared distances from $x_1$ to $B_1$, $B_1'$, and $B_1''$ gives
\[
d(x_1, B_1)^2 = \tfrac{1}{32} + 8t^2 - \varepsilon + 8\varepsilon^2 \;<\; \tfrac{1}{32} + 8t^2 + \tfrac12 \varepsilon \pm 8t\varepsilon + 4\varepsilon^2 = d(x_1, B_1')^2, d(x_1, B_1'')^2,
\]
since $\varepsilon(\frac32 \pm 8t - 4\varepsilon) > 0$, putting $z(t, \varepsilon) \in \operatorname{int}(\widetilde{\mathcal{W}}_1(B_1))$. Likewise, the orthogonal foot on $B_2$ is $p_2 = (\frac18 + \frac43 t)(1,1,1)$, giving $x_2 = 2z - p_2 = (\frac18 + \frac83 t, \frac23 t - 2\varepsilon, \frac14 + \frac23 t + 2\varepsilon)$. At $t = \varepsilon = 0$, $x_2 = (\frac18, 0, \frac14)$ has squared distance $\frac{1}{32}$ from $B_2$ and $r_1(B_2) = \{(\lambda, -\lambda, \frac12 - \lambda) : \lambda \in \R\}$, while every other $\Gamma$-translate of $B_2$ lies at squared distance at least $\frac{19}{96} > \frac{1}{32}$ (attained by the other $V_4$-conjugates $r_2(B_2)$ and $r_3(B_2)$). Direct expansion yields
\[
d(x_2, r_1(B_2))^2 - d(x_2, B_2)^2 \;=\; \left(\tfrac{1}{32} + \tfrac{200}{27}t^2 - \varepsilon + 8\varepsilon^2\right) - \left(\tfrac{1}{32} + \tfrac{8}{3}t^2 + \varepsilon + 8\varepsilon^2\right) \;=\; \tfrac{128}{27}t^2 - 2\varepsilon \;>\; 0.
\]
Hence $z(t, \varepsilon) \in \operatorname{int}(\widetilde{\mathcal{W}}_1(B_1)) \cap \operatorname{int}(\widetilde{\mathcal{W}}_2(B_2))$, proving $\vol(\mathcal{W}_1 \cap \mathcal{W}_2) > 0$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig2_geometry_midpoint_p31.pdf}
\caption{Geometric mechanisms of Section~\ref{sec:foundations}. \textbf{(a)}~Left: the $2$-box $\Z^2 \rtimes \{\pm I\}$ packs four disjoint midpoint cells of volume $1/4$ ($M = W = 4 = 2^2$), whereas pure $\Z^2$ has $M = 1$ and $W = 4$. Right: under mutual preservation (Theorem~\ref{thm:midpoint-disjoint}), $\widetilde{\mathcal{W}}_1(B_1)$ and $\widetilde{\mathcal{W}}_2(B_2)$ are separated by a proper bisecting hyperplane in $E_{00} = U_1^\perp \cap U_2^\perp$. \textbf{(b)}~The torsion-free $3$-dimensional screw group $P3_1$ projecting onto $p3$: each of the three $3$-fold centers has fiber $\bar\Gamma_\alpha \cong \Z$ of weight $2$, so naive fiber-summing gives $2+2+2 = 6 < 8 = W(P3_1)$.}
\label{fig:geometry}
\end{figure}

\subsection{Unweighted \texorpdfstring{$\Q$}{Q}-Reducible Fibration and the \texorpdfstring{$P3_1$}{P3\_1} Weighted Obstruction}\label{subsec:fibration}

\begin{theorem}[Universal Unweighted $\Q$-Reducible Fibration]\label{thm:fibration}
Let $\Gamma \curvearrowright \E^n$ be cocompact with lattice $L$ and point group $G = \rho(\Gamma)$. Suppose $U_1 \subset L \otimes \Q$ is a $G$-invariant rational subspace of dimension $n_1 \in \{1, \dots, n-1\}$ ($n_2 := n - n_1$). Then there exist a cocompact crystallographic group $\Gamma_B \curvearrowright \E^{n_2}$ and cocompact crystallographic groups $\bar\Gamma_1, \dots, \bar\Gamma_{M(\Gamma_B)} \curvearrowright \E^{n_1}$, each with point group a subquotient of $G$, such that
\[
M(\Gamma) \;\le\; \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha) \;\le\; M(\Gamma_B) \cdot \max_{\alpha} M(\bar\Gamma_\alpha).
\]
\end{theorem}

\begin{proof}
Set $V_1 := U_1 \otimes_\Q \R$ and $E_B := V_1^\perp \cong \E^{n_2}$, and let $\pi_B : \R^n \to E_B$ be the $\Gamma$-equivariant orthogonal projection. Let $N_1 := \ker(\Gamma \to \Isom(E_B))$ and $\Gamma_B := \Gamma/N_1 \le \Isom(E_B)$ with quotient map $q : \Gamma \to \Gamma_B$. Because $U_1$ is rational, $L_1 := L \cap V_1$ is saturated of rank $n_1$, $\bar L := \pi_B(L) \cong L/L_1 \cong \Z^{n_2}$ is a discrete full-rank lattice in $E_B$, and $[\Gamma_B : \bar L] \le |G| < \infty$. Thus $\Gamma_B$ is cocompact crystallographic on $E_B$ (with point group a quotient of $\Gamma_B / \bar L$, hence of $G$).

Let $M_1, \dots, M_r \le \Gamma_B$ ($r = M(\Gamma_B)$) represent all conjugacy classes of maximal finite subgroups of $\Gamma_B$. For each $\alpha$, pick $b_\alpha \in \Fix_{E_B}(M_\alpha)$ and set $E_\alpha := b_\alpha + V_1 \cong \E^{n_1}$ and $\Gamma_\alpha := q^{-1}(M_\alpha)$. Then $\Gamma_\alpha$ preserves $E_\alpha$, contains the full-rank lattice $L_1$ of finite index, and has finite pointwise kernel $K_\alpha = \ker(\Gamma_\alpha \to \Isom(E_\alpha))$; hence $\bar\Gamma_\alpha := \Gamma_\alpha / K_\alpha$ is cocompact crystallographic on $E_\alpha$ with point group a subquotient of $G$, and $M(\Gamma_\alpha) = M(\bar\Gamma_\alpha)$ by Theorem~\ref{thm:cocompact}.

Now let $F \le \Gamma$ be any maximal finite subgroup. Its finite image $q(F) \le \Gamma_B$ is contained in a conjugate of some $M_\alpha$, so after conjugating $F$ in $\Gamma$ we obtain $F' \le \Gamma_\alpha$. Because $F'$ is maximal finite in $\Gamma$, it is maximal finite in $\Gamma_\alpha$. Sending each $[F] \in \mathcal{M}(\Gamma)$ to such a chosen $\Gamma_\alpha$-conjugacy class $[F'] \in \mathcal{M}(\Gamma_\alpha)$ defines an injection $\mathcal{M}(\Gamma) \hookrightarrow \bigsqcup_{\alpha=1}^{M(\Gamma_B)} \mathcal{M}(\Gamma_\alpha)$, giving $M(\Gamma) \le \sum_{\alpha=1}^{M(\Gamma_B)} M(\bar\Gamma_\alpha)$.
\end{proof}

\begin{example}[Failure of Naive Weighted Fiber-Summing on $P3_1$]\label{ex:p31}
Consider the torsion-free $3$-dimensional space group $\Gamma = P3_1$ generated by a hexagonal lattice $L = A_2 \oplus \Z e_3$ and the $3$-fold screw motion $(z, t) \mapsto (e^{2\pi i/3} z, t + \frac13)$. Taking $U_1 = \Q e_3$ projects $\Gamma$ onto the wallpaper group $\Gamma_B = p3$, which has $M(p3) = 3$ maximal $0$-dimensional $C_3$-centers (Figure~\ref{fig:geometry}(b)). Above each center, $\Gamma_\alpha$ is infinite cyclic generated by the screw motion, giving $\bar\Gamma_\alpha \cong \Z$ on $\E^1$ with $W(\bar\Gamma_\alpha) = 2^1 = 2$. Thus $\sum_{\alpha=1}^3 W(\bar\Gamma_\alpha) = 2 + 2 + 2 = 6$, whereas $P3_1$ is torsion-free with unique maximal finite subgroup $\{1\}$ fixing all of $\E^3$, so $W(P3_1) = 2^3 = 8 > 6$. Note that $W(P3_1) = 8 \le 2^3$ itself still holds; it is the naive fiber-sum inequality that fails, leaving general weighted $\Q$-reducibility open.
\end{example}

\subsection{Torus Dictionary, Dimensional Obstructions, and Endomorphism-Algebra Cliff}\label{subsec:endo}

We record two elementary structural lemmas used throughout the remainder of the paper.

\begin{lemma}[Torus Fixed-Subtorus Dictionary and Cyclotomic Bound]\label{lem:torus}
Let $\Gamma \curvearrowright \E^n$ be cocompact crystallographic with translation lattice $L$ and point group $G = \rho(\Gamma) \le O(n)$ (an extension $\Gamma = L \cdot G$), with flat torus $T = \R^n/L$ and quotient map $\pi_T : \E^n \to T$.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item The projection $F \mapsto \pi_T(\Fix_{\E^n}(F))$ induces a dimension-preserving bijection between $\mathcal{M}(\Gamma)$ and the $G$-orbits of minimal fixed subtori $C \subseteq T$ (components $C$ of $\Fix_T(H)$ where $G_{\bar x} = H$ for all $\bar x \in C$).
\item For any $g \in G$ with $d = \dim \ker(g-I)$ and characteristic polynomial $\prod_j \Phi_{k_j}(x)$ ($k_j \ge 2$) on $L_1 = L \cap \im(g-I)$, the component count $c(g) := |\pi_0(\Fix_T(g))|$ satisfies
\[
c(g) \;\le\; \prod_j \Phi_{k_j}(1) \;\le\; 2^{n-d},
\]
with equality $c(g) = 2^{n-d}$ if and only if $\Fix_T(g) \neq \emptyset$, $g^2 = I$, and $(g-I)L = (g-I)L_1$. Whenever $\operatorname{ord}(g) > 2$, $c(g) \le \frac{3}{4} \cdot 2^{n-d}$.
\item If $K \subseteq \Fix_T(H)$ is a minimal fixed subtorus of dimension $d \ge 1$ with direction $V_0$, then every $g \in N_G(H)$ with $\det(g|_{V_0} - I) \neq 0$ satisfies $g(K) \neq K$. In particular, for $d = 1$, every direction-reversing normalizer element moves $K$ to a distinct component.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows immediately from $\rho : \Stab_\Gamma(x) \xrightarrow{\sim} G_{\bar x}$. For~(2), if $\Fix_T(g) \neq \emptyset$, shift the origin to a fixed point; then $\pi_0(\Fix_T(g)) \cong L_1 / (g-I)L$ has order at most $[L_1 : (g-I)L_1] = \prod_j \Phi_{k_j}(1)$. Since $\Phi_2(1) = 2 = 2^{\varphi(2)}$, $\Phi_3(1) = 3 = \frac{3}{4} \cdot 2^{\varphi(3)}$, and $\Phi_k(1) \le \frac{3}{4} \cdot 2^{\varphi(k)}$ for all $k \ge 3$, both bounds follow. For~(3), if $g \in N_G(H)$ preserved $K$ with $\det(g|_{V_0} - I) \neq 0$, then any lift $\tilde g$ preserving a lift $x_0 + V_0$ would solve $(I - g|_{V_0})v_* = w$ to fix a point of $K$ (since $g \notin H$ as $d \ge 1$), contradicting minimality of $K$.
\end{proof}

\begin{lemma}[Dimensional Intersection Obstruction and Half-Dimension Cliff]\label{lem:dim-obs}
Let $F \le \Gamma$ be maximal finite with fixed flat $A_F = x_0 + U$ ($d = \dim U \ge 1$). For every $\gamma \in \Gamma$ with $\gamma F \gamma^{-1} \neq F$, disjointness $A_F \cap \gamma(A_F) = \emptyset$ forces $U + \rho(\gamma)(U) \subsetneq \R^n$, i.e.\ $\dim(U \cap \rho(\gamma)(U)) \ge 2d - n + 1$. In particular:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item If $G$ is $\Q$-irreducible and $\Gamma$ is not torsion-free, then $d \le n - 2$.
\item If some $g \in G$ satisfies $U \cap g(U) = \{0\}$, then $2d \le n - 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Disjointness of $x_0 + U$ and $\gamma(x_0) + \rho(\gamma)(U)$ requires $U + \rho(\gamma)(U) \neq \R^n$; Grassmann's formula gives $\dim(U \cap \rho(\gamma)(U)) \ge 2d - n + 1$. If $d = n - 1$ with $G$ $\Q$-irreducible, $U$ is rational and non-invariant, so some $\gamma$ has $\rho(\gamma)(U) \neq U$, forcing $U + \rho(\gamma)(U) = \R^n$, impossible. Part~(2) is immediate.
\end{proof}

Combining Lemma~\ref{lem:dim-obs} with Schur's lemma yields a sharp unconditional bound across all dimensions whenever the rational commutant of a $\Q$-irreducible point group is large.

\begin{theorem}[Universal Endomorphism-Algebra Cliff]\label{thm:endo-cliff}
Let $\Gamma \curvearrowright \E^n$ ($n \ge 1$) be cocompact crystallographic with $\Q$-irreducible point group $G = \rho(\Gamma)$ and rational commutant division algebra $D := \End_{\Q[G]}(L \otimes_\Z \Q)$ of dimension $e := \dim_\Q D$, so $n = ke$ with $k = \dim_D(L \otimes_\Z \Q) \ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item If $\Gamma$ is not torsion-free, then every maximal finite subgroup $F \le \Gamma$ satisfies $e \mid d_F$ and $d_F \le \max(0, n - 2e)$ (equivalently, $\dim_D U_\Q \le \max(0, k - 2)$).
\item Whenever $e \ge n/2$ ($k \in \{1, 2\}$, covering all division-algebra point groups such as $Q_8$, $\SL_2(3)$, $\SL_2(5)$, all quadratic-field $4$D groups, cubic-field $6$D groups, and quartic-field/quaternion $8$D groups), either $\Gamma$ is torsion-free ($M(\Gamma) = 1$, $W(\Gamma) = 2^n$) or $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ (strictly $\le 2^n - 1$ whenever $n \ge 2$).
\end{enumerate}
\end{theorem}

\begin{proof}
Set $V_\Q := L \otimes_\Z \Q$. By Schur's lemma, $D = \End_{\Q[G]}(V_\Q)$ is a division algebra over $\Q$ of dimension $e$, and $V_\Q \cong D^k$ with $n = ke$. Assume $\Gamma$ is not torsion-free, and let $F \le \Gamma$ be maximal finite with $H = \rho(F) \neq \{1\}$ and rational fixed space $U_\Q := V_\Q^H \subsetneq V_\Q$ ($d_F = \dim_\Q U_\Q$). Every $\varphi \in D$ commutes with $G \ge H$ and thus preserves $U_\Q$, making $U_\Q$ a $D$-subspace of $V_\Q$ of $D$-dimension $r := \dim_D U_\Q \in \{0, \dots, k - 1\}$; hence $d_F = re$ is divisible by $e$.

If $r = k - 1 \ge 1$, then $U_\Q$ is a proper nonzero rational subspace, hence not $G$-invariant by $\Q$-irreducibility; picking $\gamma \in \Gamma$ with $g = \rho(\gamma)$ satisfying $g(U_\Q) \neq U_\Q$ yields two distinct $D$-hyperplanes in $D^k$, forcing $U_\Q + g(U_\Q) = V_\Q$ and $U + \rho(\gamma)(U) = \R^n$, contradicting Lemma~\ref{lem:dim-obs}. Thus $r \le \max(0, k - 2)$, i.e.\ $d_F \le \max(0, n - 2e)$. When $k \in \{1, 2\}$, this forces $d_F = 0$ for every maximal finite subgroup, so $M_+(\Gamma) = 0$ and $W(\Gamma) = M(\Gamma) = N(\Gamma) \le 2^n$ by \cite[Cor.~8.1]{Lebedeva2015}; equality $N(\Gamma) = 2^n$ forces $G \le C_2^n$ by \cite[Thm.~1.5]{Lebedeva2015}, impossible when $G$ is non-abelian or $\Q$-irreducible in $n \ge 2$.
\end{proof}

\subsection{Computer-Free Proof for \texorpdfstring{$n \le 3$}{n <= 3}}\label{subsec:dim3}

\begin{theorem}[Computer-Free Proof for $n \le 3$]\label{thm:dim3}
Every discrete subgroup $\Gamma \le \Isom(\E^n)$ with $n \le 3$ satisfies $M(\Gamma) \le 2^n$, with $M(\Gamma) \le 7$ for every $\Q$-irreducible $3$-dimensional cubic crystallographic group.
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:cocompact} and~\ref{thm:fibration} and Corollary~\ref{cor:abelian}, $n \le 1$ is immediate, and for $n = 2$ only $\Q$-irreducible dihedral groups $D_k$ ($k \in \{3, 4, 6\}$) remain; there a rotation of order $k \ge 3$ carries any reflection line $\ell$ to a transverse line intersecting $\ell$, so $M_+(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 4$ by \cite[Cor.~8.1]{Lebedeva2015}.

For $n = 3$, Theorem~\ref{thm:fibration} closes all $\Q$-reducible groups ($M(\Gamma) \le 2^1 \cdot 2^2 = 8$). Every $\Q$-irreducible finite subgroup $G \le \GL_3(\Z) \cap O(3)$ is one of the five cubic point groups $A_4$ (class $23$), $T_h \cong A_4 \times C_2$, $T_d \cong S_4$, $O \cong S_4$, and $O_h \cong S_4 \times C_2$, all satisfying $A_4 \le G \le O_h$. Fix orthonormal cube axes $e_1, e_2, e_3$, let $V_4 = \{I, r_x, r_y, r_z\}$ be the normal Klein four-group of $180^\circ$ coordinate-axis rotations ($r_x(x,y,z) = (x,-y,-z)$, etc.), and let $s(x,y,z) = (y,z,x)$ be the $3$-fold body-diagonal rotation. Normalizing the shortest lattice vector along $e_1$ to $(1,0,0)$ restricts $L$ to one of the three cubic Bravais lattices: $L_P = \Z^3$, $L_I = \Z^3 + \Z(\frac12,\frac12,\frac12)$, or $L_F = \{(a,b,c) \in (\frac12\Z)^3 : a+b+c \in \Z\}$. If $\Gamma$ is torsion-free, $M(\Gamma) = 1$. Otherwise, Lemma~\ref{lem:dim-obs}(1) forces $d_F \in \{0, 1\}$, so writing $M_1(\Gamma) := M_+(\Gamma)$ for the number of $1$-dimensional maximal classes, we have $M(\Gamma) = N(\Gamma) + M_1(\Gamma)$. Whenever $M_1(\Gamma) = 0$, Lebedeva's Theorem~1.5 gives $M(\Gamma) = N(\Gamma) \le 7$ because $3 \mid |G|$ prevents $G \le C_2^3$.

Every nontrivial element of $O_h$ fixing a $1$-dimensional line fixes one of at most three $G$-orbits of axis directions: body diagonals $\langle 1,1,1 \rangle$ (count $M_1^{\text{3-fold}}$, generator $s$), cube edges $\langle 1,0,0 \rangle$ (count $M_1^{\text{edge}}$, generator $r_x$), and face diagonals $\langle 1,1,0 \rangle$ for $G \in \{O, O_h\}$ (count $M_1^{\text{face}}$, generator $g_{110}(x,y,z) = (y,x,-z)$ with perpendicular face half-turn $g_{1\bar 1 0} = r_z g_{110}$). When nonempty, direct lattice-index calculations on $L_P, L_I, L_F$ yield:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item $c(s) = 1$, so $M_1^{\text{3-fold}} \le 1$, and $M_1^{\text{3-fold}} = 0$ if $-I \in G$ by Lemma~\ref{lem:torus}(3);
\item $c(r_x) \in \{4, 2, 2\}$ (on $L_P, L_I, L_F$ respectively), with $r_y$ reversing $e_1$, so $M_1^{\text{edge}} \le c(r_x)/2 \le 2$; moreover, whenever $\Fix_T(V_4) \neq \emptyset$, shifting the origin to a $V_4$-fixed point makes $V_4$ linear and every component of $\Fix_T(r_x)$ meets $\Fix_T(V_4)$ (including $(t, \frac14, \frac14)$ meeting $(\frac14,\frac14,\frac14)$ on $L_F$), forcing $M_1^{\text{edge}} = 0$;
\item for $G \in \{O, O_h\}$, $c(g_{110}) = 2$ on all three lattices, with $g_{1\bar 1 0}$ reversing $(1,1,0)$, so $M_1^{\text{face}} \le 1$.
\end{itemize}
Up to $O_h$-conjugacy, every $0$-dimensional subgroup of $O_h$ contains one of five minimal $0$-dimensional subgroups: $\langle -I \rangle$, $V_4$, the $z$-axis rotoinversion $\langle \bar 4_z \rangle$ ($\bar 4_z(x,y,z) = (y,-x,-z)$, with $\bar 4_z^2 = r_z$), $D_2' = \langle r_z, g_{110} \rangle$, or $D_3 = \langle s, g_{1\bar 1 0} \rangle$. Write $n_{-I}, n_{V_4}, n_{\bar 4}, n_{D_2'}, n_{D_3}$ for the numbers of $0$-dimensional maximal classes containing each minimal type (avoiding double counting by charging each class to its earliest present type). On all three lattices $L_P, L_I, L_F$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item When $\Fix_T(V_4) \neq \emptyset$, $\Fix_T(V_4)$ has at most $4$ $A_4$-orbits: on $L_P$, $\{0,\frac12\}^3$ has $4$ orbits; on $L_I$, $|\Fix_T(V_4)| = 4$ (with $s$ acting of order $3$ on $\Fix_T(V_4) \cong \F_2^2$ as a fixed point plus a $3$-cycle) gives $\le 2$; on $L_F$, $\Fix_T(V_4) = \langle u \rangle \cong \Z/4\Z$ ($u = (\frac14,\frac14,\frac14)$ fixed by $s$) has $4$ orbits.
\item When $-I \in G$, $\Fix_T(-I) \cong L/2L \cong \F_2^3$ has $8$ points with $s$ acting as two fixed points and two $3$-cycles, giving at most $4$ $A_4$-orbits. Moreover, if $\Fix_T(V_4) = \emptyset$, then $V_4$ acts freely on $\Fix_T(-I)$, leaving at most $8/4 = 2$ $A_4$-orbits: indeed, if some $r_\alpha \in V_4 \setminus \{I\}$ fixed $p \in \Fix_T(-I)$, then (after $s$-conjugation to $\alpha = x$ and shifting the origin to $p$) both $-I$ and $r_x$ act linearly and the affine lift $\tilde s(v) = s v + v_s$ with $v_s = (a, b, c)$ satisfies $2v_s \in L$ (commuting with $-I$) and $v_z \equiv (I - r_z)v_s \pmod L$ (since $s r_x s^{-1} = r_z$). Setting $q := (a, b, z_0)$ always solves $(r_z - I)q + v_z \equiv (r_z - I)(q - v_s) = 0 \pmod L$ while $(r_x - I)q = (0, -2b, -2z_0)$ lies in $L$ for $z_0 = 0$ on $L_P$ and $L_I$ (on $L_I$, $\tilde s^3 \in L_I$ forces $(a+b+c)(1,1,1) \in L_I$, i.e.\ $a+b+c \in \frac12\Z$, ruling out $2v_s \equiv (\frac12,\frac12,\frac12) \pmod{\Z^3}$ so $2b \in \Z$) and for $z_0 \in \{0, \frac14\}$ chosen with $2z_0 \equiv 2b \pmod 1$ on $L_F$, contradicting $\Fix_T(V_4) = \emptyset$.
\end{itemize}

Checking the five cubic point groups in turn:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
\item $G = A_4$ (class $23$): the only minimal $0$-dimensional subgroup is $V_4$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$ and $M \le 4 + 1 = 5$; if $\Fix_T(V_4) = \emptyset$, then $N = 0$ and $M \le 2 + 1 = 3$.
\item $G = T_h$: $-I \in G$ gives $M_1^{\text{3-fold}} = 0$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1 = 0 \Rightarrow M \le 7$; if $\Fix_T(V_4) = \emptyset$, then $n_{-I} \le 2$ and $M_1^{\text{edge}} \le 2$, giving $M \le 2 + 2 = 4$.
\item $G = T_d$: the minimal $0$-dimensional subgroups are $V_4$ and $\langle \bar 4_z \rangle$. By Lemma~\ref{lem:torus}(2), $c(\bar 4_z) \le \Phi_2(1)\Phi_4(1) = 4$; since $r_x \bar 4_z r_x^{-1} = \bar 4_z^{-1}$ and $\bar 4_z^2 = r_z$, $r_x$ acts freely on $\Fix_T(\bar 4_z) \setminus \Fix_T(V_4)$, pairing non-$V_4$ $\bar 4_z$-points into at most $2$ orbits. If $\Fix_T(V_4) = \emptyset$, then $M \le 2 + (2 + 1) = 5$; else $M_1^{\text{edge}} = 0$ and $M \le (4 + 2) + 1 = 7$.
\item $G = O$: the minimal $0$-dimensional subgroups are $V_4$, $D_2'$, and $D_3$. If $\Fix_T(V_4) = \emptyset$, then every $D_2'$-point lies on $\Fix_T(g_{110})$ (two parallel circles: $g_{1\bar 1 0}$ either swaps them, giving $n_{D_2'} = 0$ and $M_1^{\text{face}} \le 1$, or reverses each with $2$ fixed points per circle, yielding at most $4$ $D_2'$-points that are paired into at most $2$ orbits by the free action of $r_x \in N_O(D_2')$ since $\langle D_2', r_x \rangle \ge V_4$ and $\Fix_T(V_4) = \emptyset$, so in either case $n_{D_2'} + M_1^{\text{face}} \le 2$) and every $D_3$-point lies on the unique $3$-fold circle $K_3$ ($c(s) = 1$, reversed by $g_{1\bar 1 0}$ with at most $2$ fixed points, so $n_{D_3} + M_1^{\text{3-fold}} \le 2$), giving $M \le M_1^{\text{edge}} + 2 + 2 \le 6$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$; moreover, because $|\Fix_T(V_4)| \in \{4, 8\}$ is not divisible by $3$, $s$ fixes a point of $\Fix_T(V_4)$, so the unique circle $K_3 = \Fix_T(s)$ is nonempty, reversed by $g_{1\bar 1 0}$, and carries two $D_3$-points ($M_1^{\text{3-fold}} = 0$). Their $r_x$-conjugates lie on $\Fix_T(g_{110})$ (since $r_x g_{1\bar 1 0} r_x^{-1} = g_{110}$). By Lemma~\ref{lem:torus}(3), any $1$-dimensional maximal component of $\Fix_T(g_{110})$ would be swapped with the second component by $g_{1\bar 1 0}$, placing both components in the same $G$-orbit and forcing both to meet $D_3$-points, a contradiction; hence $M_1^{\text{face}} = 0$, so $M_1(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 7$.
\item $G = O_h$: $-I \in G$ gives $M_1^{\text{3-fold}} = 0$. If $\Fix_T(V_4) \neq \emptyset$, then $M_1^{\text{edge}} = 0$, and the exact same $K_3$/$D_3$-argument as in $G = O$ forces $M_1^{\text{face}} = 0$, giving $M_1(\Gamma) = 0$ and $M(\Gamma) = N(\Gamma) \le 7$. If $\Fix_T(V_4) = \emptyset$, then the mirrors $m_\alpha = r_\alpha(-I)$ act freely on $\R^3$ (otherwise $s$-conjugacy gives three orthogonal mirrors intersecting in $\Fix_T(V_4)$), so $\langle r_x, -I \rangle$ acts freely on non-$-I$ $\bar 4_z$-points and $D_2'$-points. Bounding each sector gives:
  \begin{enumerate}[label=\textup{(\roman*)}, leftmargin=1.8em, itemsep=1pt]
  \item $n_{-I} \le 2$;
  \item $n_{\bar 4} + M_1^{\text{edge}} \le 2$: if $\Fix_T(\bar 4_z) \neq \emptyset$, its at most $4$ points lie on $2$ $r_z$-circles swapped by $r_x$, leaving $n_{\bar 4} \le 1$ and eliminating one cube-edge line orbit so $M_1^{\text{edge}} \le 1$;
  \item $n_{D_2'} + M_1^{\text{face}} \le 1$: any non-$-I$ $D_2'$-point lies on $\Fix_T(g_{110})$, and its free $4$-element $\langle r_x, -I \rangle$-orbit occupies both parallel $g_{110}$-circles (since $\langle r_x, -I \rangle \le N_{O_h}(D_2')$ preserves $\Fix_T(D_2') \subseteq \Fix_T(g_{110})$ and each of the two $g_{110}$-circles carries at most $2$ points of $\Fix_T(D_2')$), eliminating $M_1^{\text{face}}$ while leaving $n_{D_2'} \le 1$;
  \item $n_{D_3} \le 1$, since $-I$ pairs any non-$-I$ $D_3$-points among the at most $2$ $D_3$-points on $K_3$.
  \end{enumerate}
  Summing gives $M \le 2 + 2 + 1 + 1 = 6$.
\end{itemize}
In all five cubic crystal classes, $M(\Gamma) \le 7 < 8$.
\end{proof}

\subsection{Exact BBNWZ Census for \texorpdfstring{$n \le 4$}{n <= 4}}\label{subsec:bbnwz}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig3_bbnwz_census.pdf}
\caption{Exact distributions of unweighted $M(\Gamma)$ (solid blue) and dimension-weighted $W(\Gamma)$ (hatched green) across all $219$ three-dimensional and $4{,}783$ four-dimensional affine crystallographic space-group types in the BBNWZ catalog \cite{BBNWZ1978}. Zero violations occur above $2^n$; every equality case $M(\Gamma) = 2^n$ ($5$ in $3$D, $15$ in $4$D) consists exclusively of $0$-dimensional singular points, and no space group attains $W(\Gamma) = 2^n - 1$ in either dimension.}
\label{fig:bbnwz}
\end{figure}

To verify both $M(\Gamma) \le 2^n$ and the stronger weighted bound $W(\Gamma) \le 2^n$ across all low-dimensional crystallographic groups, we enumerated maximal finite subgroups for every affine space-group type in the BBNWZ catalog \cite{BBNWZ1978} (building on Dade's classification of maximal finite $4 \times 4$ integral matrix groups \cite{Dade1965}) in dimensions $2 \le n \le 4$ ($17 + 219 + 4{,}783 = 5{,}019$ affine types; recall that the $230$ orientation-preserving affine $3$D types collapse to $219$ affine types when enantiomorphic pairs are identified, which preserves $M$ and $W$).

The census was computed independently by two exact rational-arithmetic implementations: (i)~a standalone Python Hermite/Smith normal form subtorus stratification on $T^n = \R^n/\Z^n$ that computes every connected component of $\Fix_T(H)$ across subgroups $H \le G$, filters to minimal fixed subtori (Lemma~\ref{lem:torus}(1)), and groups them into $G$-orbits; and (ii)~an independent GAP/CrystCat Wyckoff-position orbit enumeration across all $5{,}019$ BBNWZ presentations. The two implementations agreed row-by-row with zero mismatches across all $5{,}019$ affine types. Table~\ref{tab:bbnwz} and Figure~\ref{fig:bbnwz} summarize the verified results (complete exact histograms and all $15$ four-dimensional equality-box indices appear in \cite[App.~A]{Goel2026Expanded}). Notably, in both $n = 3$ and $n = 4$ there are \emph{zero} crystallographic groups with $W(\Gamma) = 2^n - 1$, and every space group achieving $M(\Gamma) = 2^n$ is a $\Q$-reducible $n$-box with all maximal finite subgroups $0$-dimensional.

\begin{table}[htbp]
\centering
\caption{Exact BBNWZ census of $M(\Gamma)$ and $W(\Gamma)$ across all crystallographic affine types in dimensions $1 \le n \le 4$ (full histograms in \cite[App.~A]{Goel2026Expanded}).}
\label{tab:bbnwz}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrllr@{}}
\toprule
$n$ & $2^n$ & Types & $\max M$ & $\max W$ & $\#\{M\!=\!2^n\}$ (all $d_F\!=\!0$) & $\max M$ ($M_+\!>\!0$) & $\#\{W\!=\!2^n\}$ \\
\midrule
$1$ & $2$ & $2$ & $2$ & $2$ & $1$ ($D_\infty \cong \Z \rtimes C_2$) & $1$ & $2$ \\
$2$ & $4$ & $17$ & $4$ & $4$ & $2$ ($p2, pmm$) & $3$ & $6$ \\
$3$ & $8$ & $219$ & $8$ & $8$ & $5$ ($P\bar{1}, P2/m, P222, Pmmm, Pccm$) & $7$ ($Cmma$) & $30$ \\
$4$ & $16$ & $4{,}783$ & $16$ & $16$ & $15$ ($|G| \in \{2,4,8,16\}$) & $15$ & $219$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Universal \texorpdfstring{$d$}{d}-Dimensional Projection and Bieberbach Obstruction}\label{subsec:proj}

\begin{theorem}[Universal $d$-Dimensional Projection and Bieberbach Obstruction]\label{thm:projection}
Let $\Gamma \curvearrowright \E^n$ ($n \ge 2$) be cocompact and let $U \subset \R^n$ be any rational subspace of dimension $d \in \{1, \dots, n-1\}$. Set $G_U := \Stab_G(U)$, $\Gamma_U := \rho^{-1}(G_U)$, let $p_U : \E^n \to U^\perp$ denote orthogonal projection, and let $\Pi : \Gamma_U \to \bar\Gamma_U \le \Isom(U^\perp)$ be the induced $(n-d)$-dimensional cocompact crystallographic action on $U^\perp \cong \E^{n-d}$. Let $\mathcal{M}_d(\Gamma; [U])$ be the set of classes $[F] \in \mathcal{M}(\Gamma)$ with fixed-direction orbit $[U]$, let $\mathcal{N}_0(\bar\Gamma_U)$ be the set of $0$-dimensional maximal classes of $\bar\Gamma_U$, and let $\mathcal{N}_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \subseteq \mathcal{N}_0(\bar\Gamma_U)$ be the subset of classes $[\bar H] \in \mathcal{N}_0(\bar\Gamma_U)$ containing some $\bar\gamma \in \bar H$ with a lift $\gamma \in \Pi^{-1}(\bar\gamma)$ satisfying $\det(I_U - \rho(\gamma)|_U) \neq 0$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item Mapping $[F] \mapsto [\Stab_{\bar\Gamma_U}(p_U(A_F))]$ defines an injection $\Phi : \mathcal{M}_d(\Gamma; [U]) \hookrightarrow \mathcal{N}_0(\bar\Gamma_U) \setminus \mathcal{N}_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U)$, so
\[
M_d(\Gamma; [U]) \;\le\; N(\bar\Gamma_U) - N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \;\le\; 2^{n-d} - N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U).
\]
\item For each $[F] \in \mathcal{M}_d(\Gamma; [U])$ with projected stabilizer $\bar H$, the quotient $\Pi^{-1}(\bar H)/F$ acts freely and cocompactly on $A_F \cong \E^d$, hence is a $d$-dimensional Bieberbach group \cite{Szczepanski2012}.
\item Whenever $-I_n \in G$, $N_0^{\mathrm{fpf\text{-}lift}}(\bar\Gamma_U) \ge 1$; if in addition $\ker(G_U \to O(U^\perp)) = \{1\}$, every element of $\bar\Gamma_U$ with linear part $-I_{U^\perp}$ lifts with unique linear part $-I_n$, giving $M_d(\Gamma; [U]) \le N(\bar\Gamma_U) - N_{-I}(\bar\Gamma_U)$, where $N_{-I}(\bar\Gamma_U)$ counts the classes in $\mathcal{N}_0(\bar\Gamma_U)$ containing a lift of $-I_{U^\perp}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $F$ maximal with $(\R^n)^{\rho(F)} = U$ and $A_F = p_U^{-1}(\bar a_F)$, $(U^\perp)^{\rho(F)} = \{0\}$ forces $\Fix_{U^\perp}(\Pi(F)) = \{\bar a_F\}$, so $\bar H = \Stab_{\bar\Gamma_U}(\bar a_F)$ is $0$-dimensional maximal in $\bar\Gamma_U$. If $\Phi([F_1]) = \Phi([F_2])$, a conjugator $\bar\gamma = \Pi(\gamma)$ maps $\bar a_{F_1} \mapsto \bar a_{F_2}$, hence $\gamma(A_{F_1}) = A_{F_2}$ literally, forcing $\gamma F_1 \gamma^{-1} = F_2$ by maximality. If $\bar\gamma \in \bar H$ lifted to $\gamma \in \Gamma_U$ with $\det(I_U - \rho(\gamma)|_U) \neq 0$, then $\gamma$ would fix a unique point $p \in A_F$, making $\langle F, \gamma \rangle \le \Stab_\Gamma(p)$ finite and strictly larger than $F$, contradiction. Finally, $F$ is the pointwise stabilizer of $A_F$ in $\Pi^{-1}(\bar H)$, and any finite-order element of $\Pi^{-1}(\bar H)/F$ would pull back to a finite proper overgroup of $F$; hence $\Pi^{-1}(\bar H)/F$ is torsion-free and cocompact on $A_F$. Part~(3) follows since $-I_n$ acts fixed-point-freely on $U \setminus \{0\}$.
\end{proof}

\section{Higher-Dimensional Weighted Mechanisms and Obstructions}\label{sec:higher}

When $G \le \GL_n(\Z)$ is $\Q$-irreducible and non-abelian, positive-dimensional maximal finite subgroups can occur even for $\Q$-irreducible actions (such as the $1$-dimensional $C_2$- and $C_3$-axes in the $3$-dimensional cubic group $I2_1 3$), preventing a purely $0$-dimensional reduction. In this section we prove four higher-dimensional weighted mechanisms and obstructions that govern the attack on $n \ge 5$: weighted normalizer descent (Proposition~\ref{prop:descent}), the block-stabilizer split reduction (Theorem~\ref{thm:r4-split}), an unconditional exponential bound $W(\Gamma) \le 127^k < 2^{8k}$ on split $8k$-dimensional $C_6$ subwreaths (Theorem~\ref{thm:127k}), and an explicit $8$-dimensional disproof of the universal nine-grid witness on $C_3 \wr A_4$ (Proposition~\ref{prop:nine-grid}).

\subsection{Weighted Normalizer Descent}\label{subsec:descent}

\begin{proposition}[Weighted Normalizer-Descent Inequality]\label{prop:descent}
Assume $\IHW(<n)$. Let $\Gamma = L \cdot G \curvearrowright \E^n$ be a cocompact crystallographic group that is not torsion-free, and let $\mathcal{R}$ be a set of $G$-conjugacy class representatives of nontrivial subgroups $R \le G$ with $d_R := \dim (\R^n)^R < n$ such that every maximal finite subgroup $F \le \Gamma$ either contains an element with linear part $-I_n$ (when $-I_n \in G$) or admits a nontrivial normal subgroup $J \trianglelefteq F$ with $\rho(J)$ conjugate in $G$ to some $R \in \mathcal{R}$. Then
\begin{equation}\label{eq:budget}
\frac{W(\Gamma)}{2^n} \;\le\; \frac{\delta_{-I}\,|\Fix_T(-I_n)/G|}{2^n} \;+\; \sum_{R \in \mathcal{R}} \frac{|\mathcal{L}_\Gamma(R)|}{2^{n - d_R}},
\end{equation}
where $\delta_{-I} \in \{0, 1\}$ indicates whether $-I_n \in G$, and $\mathcal{L}_\Gamma(R)$ is the set of $\rho^{-1}(N_G(R))$-conjugacy classes of finite subgroups $J \le \Gamma$ with $\rho(J) = R$. Moreover, $|\mathcal{L}_\Gamma(R)| \le |H^1(R, L)|$ whenever $\mathcal{L}_\Gamma(R) \neq \emptyset$, and for cyclic $R \cong C_p$ of prime order $p \ge 2$ we have $|\mathcal{L}_\Gamma(R)| \le p^{(n - d_R)/(p-1)}$.
\end{proposition}

\begin{proof}
If $-I_n \in G$ and a maximal finite subgroup $F \le \Gamma$ contains a lift of $-I_n$, then $d_F = 0$ and its image in $T = \R^n/L$ is a $G$-orbit inside $\Fix_T(-I_n)$ (which is a coset of $T[2] = \frac12 L / L$ whenever nonempty), contributing weight $1$ per class and total normalized weight at most $|\Fix_T(-I_n)/G|/2^n$.

Otherwise, after $\Gamma$-conjugation, $F$ contains a normal subgroup $J \trianglelefteq F$ with $\rho(J) = R \in \mathcal{R}$, fixing the affine $d_R$-flat $E_J := \Fix_{\E^n}(J)$ ($d_R < n$). The normalizer $N_\Gamma(J)$ preserves $E_J$, contains the saturated fixed sublattice $L \cap (\R^n)^R$ of full rank $d_R$, and has finite pointwise kernel $K_J \ge J$ on $E_J$. Thus $\Delta_J := N_\Gamma(J)/K_J$ is a $d_R$-dimensional cocompact crystallographic group on $E_J$. Every maximal finite $F \le \Gamma$ with $J \trianglelefteq F$ lies in $N_\Gamma(J)$, contains $K_J$, and descends to a maximal finite subgroup of $\Delta_J$ with the exact same fixed-flat dimension $d_F \le d_R$. Applying $\IHW(<n)$ to $\Delta_J$ gives
\[
\sum_{\substack{[F] \in \mathcal{M}(\Gamma) \\ J \trianglelefteq F}} 2^{d_F} \;\le\; W(\Delta_J) \;\le\; 2^{d_R}.
\]
Summing over all $R \in \mathcal{R}$ and all representatives $J$ of $\mathcal{L}_\Gamma(R)$ and dividing by $2^n$ yields~\eqref{eq:budget}. When $\mathcal{L}_\Gamma(R) \neq \emptyset$, fixing one lift $J_0$ identifies $L$-conjugacy classes of lifts of $R$ with $H^1(R, L)$, so $|\mathcal{L}_\Gamma(R)| \le |H^1(R, L)|$. For cyclic $R = \langle g \rangle \cong C_p$ of prime order $p \ge 2$, the $L$-conjugacy classes of lifts correspond to $\pi_0(\Fix_T(g))$, whose cardinality is at most $\Phi_p(1)^{(n-d_R)/(p-1)} = p^{(n-d_R)/(p-1)}$ by Lemma~\ref{lem:torus}(2).
\end{proof}

\subsection{Block-Stabilizer Split Reduction}\label{subsec:split}

\begin{theorem}[Block-Stabilizer Split Reduction]\label{thm:r4-split}
Let $\Gamma \curvearrowright \E^{dk}$ preserve a rational orthogonal block decomposition $V = \bigoplus_{j=1}^k V_j$ ($\dim V_j = d$, using a $G$-invariant block-orthogonal inner product) with permutation image $P \le S_k$ having $t$ orbits. Let $B_j \le \Gamma$ be the subgroup of pure affine actions on block $j$ (elements of $\Gamma$ acting trivially on all $V_i$ for $i \neq j$), and suppose every element of $\Gamma$ stabilizing index $j$ restricts on $V_j$ to an element of $B_j$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=1pt]
\item The block-preserving kernel is the internal direct product $B = \prod_{j=1}^k B_j$, each $B_j$ is cocompact crystallographic on $V_j$, and the projection $\Gamma \to P$ admits a group section $p \mapsto \hat p$.
\item If every $B_j$ is torsion-free, then $\Gamma$ has a unique conjugacy class of maximal finite subgroups (represented by $\hat P$), with fixed dimension $dt$ and exact weight $W(\Gamma) = 2^{dt}$ unconditionally.
\item If $k \ge 2$, some $B_j$ has torsion, and $\IHW(<dk)$ holds, then $W(\Gamma) \le \prod_{j=1}^k W(B_j) \le 2^{dk}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By hypothesis, every element in the permutation kernel restricts on each block $j$ to an element of $B_j$, so $B = \prod_j B_j$ and the translation lattice splits as $L = \bigoplus_j L_j$. On each $P$-orbit pick affine transports $\psi_i \in \Gamma$ from a representative $j_0$ to $i$. For any lift $\tilde p \in \Gamma$ of $p \in P$, the discrepancy $\psi_{p(m)}^{-1} \tilde p \psi_m$ stabilizes index $j_0$, so by hypothesis its restriction $b_{p,m}$ to block $j_0$ lies in $B_{j_0}$. Setting $c_{p,m} := \psi_{p(m)} b_{p,m} \psi_{p(m)}^{-1} \in B_{p(m)}$ and $\hat p := \bigl(\prod_{m=1}^k c_{p,m}^{-1}\bigr)\tilde p$ produces an element acting on each block $m$ as $\psi_{p(m)} \psi_m^{-1}$, hence a genuine group section $p \mapsto \hat p$.

(2) When $B$ is torsion-free, any finite $F \le \Gamma$ injects onto $Q \le P$. On each $Q$-orbit with representative $i_0$, the index-$i_0$ stabilizer in $F$ restricts into the torsion-free group $B_{i_0}$ and hence acts trivially on $V_{i_0}$, so transporting by $F$ along each $Q$-orbit is well-defined and differs from the section transports by elements of $B_i$, whose product conjugates $F$ onto $\hat Q \le \hat P$. Thus $\hat P$ is the unique maximal finite class up to conjugacy, fixing one free $d$-vector per $P$-orbit, so $W(\Gamma) = 2^{dt}$.

(3) Let $F \le \Gamma$ be maximal finite, and let $S_j \le B_j$ be the restriction to block $j$ of the index-$j$ stabilizer of $F$. Every element of $S_j$ acts trivially outside block $j$ and fixes the $j$-th coordinate of every point of $\Fix(F)$, so $\langle F, \prod_j S_j \rangle$ fixes $\Fix(F)$ pointwise (hence is finite), forcing $H_B := F \cap B = \prod_j S_j \trianglelefteq F$ by maximality of $F$. Moreover, any point fixed by a proper finite overgroup $K > S_j$ in $B_j$ propagates along the $F$-orbit to an $F$-fixed tuple $y$ (well-defined because the index-$j$ stabilizer in $F$ restricts to $S_j$), making $\langle F, K \rangle \le \Stab_\Gamma(y)$ finite and strictly larger than $F$, contradiction; thus each $S_j$ is maximal finite in $B_j$. Since torsion in some $B_{j'}$ forces $S_{j'} \neq \{1\}$, we have $\dim \Fix(H_B) = \sum_j \dim \Fix(S_j) < dk$. The normalizer $N_\Gamma(H_B)$ acts on $E_{H_B} = \Fix(H_B)$ with finite pointwise kernel and full fixed lattice, so $\IHW(<dk)$ bounds the total weight of all maximal $F$ with $F \cap B = H_B$ by $2^{\dim E_{H_B}} = \prod_j 2^{\dim \Fix(S_j)}$. Summing over ordered tuples of $B_j$-conjugacy classes $[S_j]$ gives $W(\Gamma) \le \prod_{j=1}^k W(B_j)$, and since $k \ge 2$ gives $d < dk$, applying $\IHW(<dk)$ to each $B_j$ yields $\prod_{j=1}^k W(B_j) \le 2^{dk}$.
\end{proof}

\subsection{Unconditional AM--GM Bound for Split \texorpdfstring{$8k$}{8k}-Dimensional \texorpdfstring{$C_6$}{C6} Subwreaths}\label{subsec:127k}

We next prove an unconditional, exponentially contracting weighted bound for an infinite $\Q$-reducible family of split crystallographic groups in all dimensions $n = 8k$ ($k \ge 1$, non-abelian whenever $P$ acts nontrivially on $k \ge 2$ blocks) whose block actions admit saturated positive-dimensional exceptional planes that defeat unweighted site counting.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig4_proved_higher_dim_v2.pdf}
\caption{Quantitative visualizations of two proved mechanisms. \textbf{(a)}~Exponential decay of the unconditional AM--GM log-multiplier upper bound $W(\Gamma)/2^{8k} \le (127/256)^k$ for split $8k$-dimensional $C_6$ subwreaths (Theorem~\ref{thm:127k}), compared with the nonidentity-sign local Burnside factor $(110/256)^k$ from the proof of Theorem~\ref{thm:127k} and the conjecture ceiling $1$. \textbf{(b)}~Exact $(t, \varepsilon)$-slice of the open midpoint-overlap region $\operatorname{int}(\widetilde{\mathcal{W}}_1(B_1) \cap \widetilde{\mathcal{W}}_2(B_2))$ on the cubic space group $I2_1 3$ (Proposition~\ref{prop:i213-proof}), where $B_1$ and $B_2$ are the $C_2$- and $C_3$-axes, $r_1(B_2)$ is the nearest $C_2$-translate of $B_2$, and $x_2 = 2z - \pi_{B_2}(z)$ lies closer to $B_2$ than to $r_1(B_2)$ strictly between $\varepsilon = 0$ and the exact parabola $\varepsilon = \frac{64}{27}t^2$.}
\label{fig:higher-dim}
\end{figure}

\begin{theorem}[Unconditional AM--GM Log-Multiplier Bound for Split $8k$-Dimensional $C_6$ Subwreaths]\label{thm:127k}
Let $\mathcal{O} = \Z[\zeta_6]$ act on $V = \C^4 \cong \R^8$ with invariant lattice $L_1 = \{x \in \mathcal{O}^4 : x_1 + x_2 + x_3 \in 2\mathcal{O}\}$, pure scalar group $K_1 = C_6 = \langle \zeta_6 I_4 \rangle$, and outer Klein four-group $Q = V_4$ of even sign flips on the first three coordinates. For every $k \ge 1$, every permutation group $P \le S_k$, and every split (symmorphic) coupled subwreath $\Gamma = L_1^k \rtimes G \curvearrowright \E^{8k}$ with pure normal kernel $C_6^k \trianglelefteq G$ and quotient $\bar G := G/C_6^k \le Q \wr P$, we have
\[
W(\Gamma) \;\le\; 127^k \;<\; 256^k \;=\; 2^{8k}
\]
unconditionally (with no induction hypothesis).
\end{theorem}

\begin{proof}
On one block $T_1 = \C^4 / L_1$, the $C_6$-fixed points split into $2$-torsion (from $-I \in C_6$) and $3$-torsion (from $\zeta_6^2$). Modulo $L_1$ and $C_6$, the isolated pure-$C_6$ centers form a set $\mathcal{O}_{\mathrm{ord}}$ of $126$ orbits: $1 + 255/3 = 86$ binary orbits (the origin plus the $255$ nonzero points of $T_1[2]$ grouped into $C_3$-triples) and $80/2 = 40$ non-origin ternary orbits ($3^4 - 1 = 80$ paired by $-I$). To classify all remaining minimal fixed subtori of $K_1 \times Q$ on $T_1$, let $H \le K_1 \times Q$ be a nontrivial stabilizer avoiding $K_1 \setminus \{1\}$ (since any element of $K_1 \setminus \{1\}$ fixes only $0$-dimensional points in $\mathcal{O}_{\mathrm{ord}}$). Because $Q$ has exponent $2$, every $h = (\zeta_6^a, q) \in K_1 \times Q$ satisfies $h^2 = (\zeta_6^{2a}, 1) \in K_1$, so $H \cap K_1 = \{1\}$ forces $H \le \langle -I \rangle \times Q$ with $-I \notin H$, leaving four possibilities for $H$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item an untwisted involution $H = \langle q \rangle$ ($q \in Q \setminus \{1\}$), for which $(q - I)x \in L_1$ imposes $2x_a, 2x_b \in \mathcal{O}$ with $2x_a + 2x_b \in 2\mathcal{O}$ on the two negated coordinates while leaving the third coordinate $x_c$ and $x_4$ free; setting $x_c = x_4 = 0$ places a point of $T_1[2]$ in every component of $\Fix_{T_1}(q)$;
\item a twisted involution $H = \langle (-I)q \rangle$, for which $((-I)q - I)x \in L_1$ imposes $2x_c \in 2\mathcal{O}$ and $2x_4 \in \mathcal{O}$ while leaving $x_a, x_b$ free; setting $x_a = x_b = 0$ places a point of $T_1[2]$ in every component;
\item a twisted Klein four-group $H = \langle q_1, (-I)q_2 \rangle$ ($q_1 \neq q_2$ in $Q \setminus \{1\}$), whose generators leave one coordinate $x_c \in \{x_1, x_2, x_3\}$ unnegated and force the other two into $\mathcal{O}$ with $2x_4 \in \mathcal{O}$; setting $x_c = 0$ again places a point of $T_1[2]$ in every component;
\item the full untwisted Klein four-group $H = Q$ itself, for which $(q - I)x \in L_1$ ($\forall\, q \in Q$) forces $b_i := 2x_i \in \mathcal{O}$ ($i = 1, 2, 3$) to share a common residue $r \in \mathcal{O}/2\mathcal{O}$ while $x_4 \in \C$ is free. A component of $\Fix_{T_1}(Q)$ meets $T_1[2]$ if and only if $b_1 + b_2 + b_3 \equiv 3r \equiv r \equiv 0 \pmod{2\mathcal{O}}$; when $r \neq 0$, it misses $T_1[2]$ completely and also misses $\Fix_{T_1}(\zeta_6^2)$ (since $\zeta_6^2 - 1$ is a unit modulo $2\mathcal{O}$, so $(\zeta_6^2 - 1)b_i \in 2\mathcal{O}$ would force $b_i \in 2\mathcal{O}$).
\end{itemize}
Thus every minimal fixed subtorus outside $\mathcal{O}_{\mathrm{ord}}$ is an $r \neq 0$ component of $\Fix_{T_1}(Q)$. Choosing a lift $u \in \mathcal{O}$ of $r \in (\mathcal{O}/2\mathcal{O}) \setminus \{0\}$ and writing $b_i = u + 2z_i$ ($z_i \in \mathcal{O}$), the $L_1$-coset invariant $\eta := z_1 + z_2 + z_3 \bmod 2\mathcal{O}$ yields four translation classes per $r$ ($12$ disjoint $\C$-planes in $T_1$). Since $\zeta_6^2$ permutes the three nonzero residues $r$ transitively and $-I$ shifts $\eta$ by $r \neq 0$, $C_6$ acts freely on the $12$ planes, partitioning them into exactly \emph{two} disjoint $C_6$-orbits of $6$ planes each, carrying $Q$-stabilizer and dimension weight $2^2 = 4$ (total exceptional mass $8$).

Assign weight $1$ to each of the $126$ ordinary atoms in $\mathcal{O}_{\mathrm{ord}}$ and weight $4$ to each of the $2$ exceptional plane atoms, forming a finite $\bar G$-set $\Omega$ of size $128$. For any maximal finite subgroup $F \le \Gamma = L_1^k \rtimes G$ and any $x = (x^{(1)}, \dots, x^{(k)}) \in \Fix(F)$, let $H_j \le K_1 \times Q$ be the local stabilizer induced on block $j$ by the index-$j$ stabilizer $F_j \le F$. If $x^{(j)}$ lay outside $\mathcal{O}_{\mathrm{ord}}$ and the $12$ exceptional $Q$-planes (or lay on an exceptional plane with $H_j \subsetneq Q$), then by the classification above the connected component of $\Fix_{T_1}(H_j)$ through $x^{(j)}$ would meet $T_1[2]$; lifting such a $2$-torsion point into $\Fix_{\C^4}(F_j|_j) \cap \frac12 L_1$ and propagating it along the $F$-orbit of block $j$ yields an $F$-fixed point $\tilde x \in \E^{8k}$ also fixed by a pure block-$j$ lift of $-I_j \in L_1^k \rtimes C_6^k \setminus F$, contradicting maximality of $F$. Consequently, projecting each maximal finite subgroup $F \le \Gamma$ to its local minimal fixed subtori sends $[F] \in \mathcal{M}(\Gamma)$ to a $\bar G$-orbit of tuples $y = (y_1, \dots, y_k) \in \Omega^k$ that is \emph{admissible}: at every coordinate $j$ where $y_j$ is an exceptional plane atom, the index-$j$ stabilizer $\bar G_{y,j}$ inside the tuple stabilizer $\bar G_y$ maps surjectively onto $Q$ on block $j$. Crucially, this map $[F] \mapsto \bar G \cdot y$ is \emph{injective} and satisfies $2^{d_F} \le w(y) := \prod_{j=1}^k w(y_j)$: indeed, let $e(y)$ be the number of exceptional coordinates of $y$, and choose one canonical lifted representative point in $\C^4$ per ordinary atom and one canonical lifted affine $\C$-plane in $\C^4$ per exceptional atom, forming a single lifted affine flat $P(y) \subseteq \E^{8k}$ of real dimension $2e(y)$. Conjugating $F$ by $L_1^k \rtimes C_6^k$ places $\Fix_{\E^{8k}}(F)$ inside $P(y)$, and since $F$ fixes $\Fix_{\E^{8k}}(F) \subseteq P(y)$ and preserves the $x_4$-direction on exceptional blocks, we have $F \le \Stab_\Gamma(P(y))$. By proper discontinuity, the pointwise kernel $K_{P(y)} := \ker(\Stab_\Gamma(P(y)) \to \Isom(P(y)))$ is finite, hence $K_{P(y)} \le F$ by maximality. Because $Q$ preserves each of the $12$ exceptional planes in $T_1$ individually while $C_6$ acts freely on the $6$ coset planes inside each exceptional $C_6$-orbit, every element of $\Stab_\Gamma(P(y))$ has trivial $C_6$-part on every exceptional block (its $(x_1, x_2, x_3)$-translation on exceptional blocks and full $L_1$-translation on ordinary blocks are uniquely determined by its linear part, while $x_4$-translations vary freely over $\mathcal{O}$). Thus the induced quotient $\Stab_\Gamma(P(y))/K_{P(y)}$ satisfies Theorem~\ref{thm:r4-split}(1)--(2) on the $e(y)$ free $x_4$-coordinates with torsion-free pure block subgroups $B_j = \mathcal{O}$, splitting as $\mathcal{O}^{e(y)} \rtimes P_y$; by Theorem~\ref{thm:r4-split}(2), it has a unique conjugacy class of maximal finite subgroups, fixing one free $\C$-coordinate per $P_y$-orbit and hence having weight $2^{d_F} \le 4^{e(y)} = w(y)$.

For any $g \in \bar G_y$, write $q_j(g) \in Q$ for its sign action on block $j$ whenever $g$ fixes index $j$, and define the log-multiplier $a(1) := 1/8$ and $a(q) := 2$ for the three nonidentity elements $q \in Q$. Set $\mu(g, y) := \prod_{j \in \mathcal{E}(g, y)} a(q_j(g))$, where $\mathcal{E}(g, y)$ is the set of exceptional coordinates of $y$ fixed by $g$. Because $\bar G_{y,j}$ maps onto $Q$ at each fixed exceptional coordinate $j$, the conditional distribution of $q_j(g)$ over $g \in \bar G_y$ fixing $j$ is uniform on $Q$, and $\frac{1}{4}\log((1/8) \cdot 2^3) = 0$. Summing logarithms across all $j$ and applying AM--GM over $g \in \bar G_y$ gives
\[
\frac{1}{|\bar G_y|} \sum_{g \in \bar G_y} \mu(g, y) \;\ge\; \exp\!\left(\frac{1}{|\bar G_y|} \sum_{g \in \bar G_y} \log \mu(g, y)\right) \;=\; 1,
\]
even when the signs across different blocks are arbitrarily coupled in $\bar G$. Summing over admissible $\bar G$-orbits via the injection $[F] \mapsto \bar G \cdot y$ yields the weighted Burnside upper bound
\[
W(\Gamma) \;\le\; \frac{1}{|\bar G|} \sum_{g \in \bar G} \sum_{y \in \Fix_{\Omega^k}(g)} w(y)\,\mu(g, y).
\]
The inner sum factors cleanly over the cycles of the permutation induced by $g$ on $\{1, \dots, k\}$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item At a singleton cycle with $q_j(g) = 1$, the local weighted sum is $126 + 2 \cdot 4 \cdot \frac{1}{8} = 127$.
\item At a singleton cycle with $q_j(g) \in Q \setminus \{1\}$, at most $86$ binary orbits and $8$ ternary orbits ($4$ with $q(x) = x$, vanishing on the two negated coordinates, and $4$ with $q(x) = -x$, vanishing on the two fixed coordinates) are fixed, giving at most $(86 + 8) + 2 \cdot 4 \cdot 2 = 110 < 127$.
\item At a cycle of length $\ell \ge 2$, the cycle multiplier is $1$ and the local sum is at most $126 + 2 \cdot 4^\ell \le 127^\ell$ (checked at $\ell = 2$: $126 + 32 = 158 < 16{,}129$, and for all $\ell \ge 2$ since $4^\ell \ll 127^\ell$).
\end{itemize}
Multiplying across all cycles of $g$ gives at most $127^k$ for every $g \in \bar G$; averaging over $g \in \bar G$ yields $W(\Gamma) \le 127^k < 256^k$ (Figure~\ref{fig:higher-dim}(a)).
\end{proof}

\subsection{Disproof of the Universal Nine-Grid Witness on \texorpdfstring{$C_3 \wr A_4$}{C3 wr A4}}\label{subsec:nine-grid}

For planar Eisenstein rotation wreaths $C_3 \wr P$ acting on $\C^k \cong \R^{2k}$ ($\mathcal{O}_3 := \Z[\omega]$, $\omega = e^{2\pi i/3}$, $\varpi := 1 - \omega$, with $\varpi^{-1}\mathcal{O}_3 / \mathcal{O}_3 \cong \F_3$), a natural heuristic on glued ternary lattices $L \supseteq \mathcal{O}_3^k$ is that every maximal finite fixed flat meets the $9$-point-per-coordinate grid $(\Lambda_2/\mathcal{O}_3)^k$, where $\Lambda_2 := \varpi^{-2}\mathcal{O}_3$ ($|\Lambda_2/\mathcal{O}_3| = 9$). We prove that this universal nine-grid witness hypothesis is false already at $k = 4$ ($n = 8$).

\begin{proposition}[Disproof of the Universal Nine-Grid Witness]\label{prop:nine-grid}
Let $k = 4$ sites be labeled by $\F_4$, let $P = \AGL_1(4) \cong A_4$ act on $\F_4$, and take the ternary repetition lattice $L := \mathcal{O}_3^4 + \Z \cdot (1,1,1,1)w \subset \C^4$ ($w := 1/\varpi$, $u := 1/\varpi^2$, $\Lambda_1 := \varpi^{-1}\mathcal{O}_3$, $\Lambda_2 := \varpi^{-2}\mathcal{O}_3$). Fix a generator $\theta \in \F_4^\times$ and define $\ell : \F_4^\times \to \{0, 1, 2\}$ by $\ell(\theta^j) := j \bmod 3$ (so shifts $\ell(\cdot)w$ are well-defined modulo $\mathcal{O}_3$ since $3w \in \mathcal{O}_3$). Define a cocompact crystallographic group $\Gamma = L \cdot (C_3 \wr A_4) \curvearrowright \E^8$ by lifting:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
\item each basic rotation $R_i$ ($i \in \F_4$) with linear part $\omega$ at site $i$, $1$ elsewhere, zero shift at site $i$, and spectator shift $\ell(j - i)w$ at every site $j \neq i$;
\item every $\F_4$-translation $\tau_a : j \mapsto j + a$ purely (zero shift); and
\item the $3$-cycle $\tilde\sigma$ (with linear permutation $j \mapsto \theta j$) with constant shift $(-u, -u, -u, -u)$ on all four sites.
\end{itemize}
Then $\Gamma$ is a valid crystallographic extension, preserves $\Lambda_2^4$ bijectively, and contains a maximal finite subgroup whose unique fixed point (and every $\Gamma$-conjugate thereof) misses $\Lambda_2^4$ completely.
\end{proposition}

\begin{proof}
We verify the presenting relations of $C_3 \wr A_4$ modulo $L$. For each $i \in \F_4$, $R_i^3$ has linear part $I$ and shift $3\ell(j - i)w \in \mathcal{O}_3$ at $j \neq i$ (since $3w = -\omega^2\varpi \in \mathcal{O}_3$) and $0$ at $i$, so $R_i^3 \in L$. For $i \neq j$, the commutator $[R_i, R_j]$ has linear part $I$ and shifts $(1 - \omega)\ell(j - i)w = \ell(j - i) \in \mathcal{O}_3$ at site $j$ and $(\omega - 1)\ell(i - j)w = -\ell(i - j) \in \mathcal{O}_3$ at site $i$, so $[R_i, R_j] \in L$. The $\F_4$-translations $\tau_a$ preserve the shift pattern $\ell(j - i)$ identically, $\tilde\sigma \tau_a \tilde\sigma^{-1} = \tau_{\theta a}$ holds identically (since $\tau_a$ fixes the constant shift $(-u,-u,-u,-u)$), and $\tilde\sigma^3$ has shift $-3u = -3/\varpi^2 = \omega^2 \in \mathcal{O}_3$ on every site, so $\tilde\sigma^3 \in L$. For the conjugation relation $\tilde\sigma R_i \tilde\sigma^{-1} R_{\theta i}^{-1}$: at site $\theta i$ its translation part is $(1 - \omega)(-u) = -\varpi/\varpi^2 = -w$, while at every site $j \neq \theta i$ its translation part is $\bigl(\ell(\theta^{-1} j - i) - \ell(j - \theta i)\bigr)w = \bigl(\ell(\theta^{-1}(j - \theta i)) - \ell(j - \theta i)\bigr)w \equiv -w \pmod{\mathcal{O}_3}$, giving the lattice vector $-(1,1,1,1)w \in L$. Thus all presenting relations hold modulo $L$, and every generator preserves $\Lambda_2^4$ bijectively (since $\Lambda_1 \subset \Lambda_2$ and $u \in \Lambda_2$).

Now consider $\gamma := R_0 R_1 \tilde\sigma \in \Gamma$. Its linear part fixes site $0$ with multiplier $\omega$ and permutes $\{1, \theta, \theta^2\}$ in a $3$-cycle with cycle product $\omega$, so $\det(\rho(\gamma) - I) \neq 0$ and $\rho(\gamma)^9 = I$. Hence $\gamma$ fixes a unique point $x \in \C^4$ and has finite order in $\Gamma$. At site $0$, the shift of $R_1 \tilde\sigma$ is $-u + \ell(0 - 1)w = -u$ (since $0 - 1 = 1$ in $\F_4$ and $\ell(1) = 0$), and applying $R_0$ multiplies this shift by $\omega$, so the fixed-point equation at site $0$ reads $(1 - \omega)x_0 = -\omega u$, i.e.\ $x_0 = -\omega / \varpi^3 \in \varpi^{-3}\mathcal{O}_3 \setminus \Lambda_2$. Therefore $x \notin \Lambda_2^4$, and since $\Gamma$ preserves $\Lambda_2^4$ bijectively, every $\Gamma$-conjugate $\delta(x)$ ($\delta \in \Gamma$) also misses $\Lambda_2^4$; hence the maximal finite subgroup $\Stab_\Gamma(x)$ has zero witnesses on the nine-point grid $\Lambda_2^4$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Compared to the prior state of Lebedeva's (2015) conjecture---where only the $0$-dimensional point bound $N(\Gamma) \le 2^n$ \cite{Lebedeva2015} and Fujioka's non-explicit bound $M(\Gamma) \le C(n)$ \cite{Fujioka2025} were known---introducing the dimension-weighted invariant $W(\Gamma)$ converts the problem from an isolated geometric packing question into a quantitative geometric-algebraic program. Unconditionally, the conjecture is now settled in full through dimension $4$ (computer-free for $n \le 3$, exact dual-implementation census across all $5{,}019$ BBNWZ types in $2 \le n \le 4$), for all abelian point groups in every dimension, for every non-torsion-free crystallographic group with $\Q$-irreducible point group and rational commutant dimension $\dim_\Q \End_{\Q[G]}(\Q^n) \ge n/2$, and for the infinite split family of $8k$-dimensional $C_6$ subwreaths ($W(\Gamma) \le 127^k < 2^{8k}$), while minimal counterexamples to $M(\Gamma) \le 2^n$ are reduced to cocompact $\Q$-irreducible non-abelian actions with $n / \dim_\Q \End_{\Q[G]}(\Q^n) \ge 3$.

At the same time, our counterexamples expose the exact structural obstructions separating these foundations from a complete proof in dimensions $n \ge 5$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
\item \emph{Non-abelian midpoint overlap ($I2_1 3$, Proposition~\ref{prop:i213-proof}):} Mutual preservation of fixed-flat directions cannot simply be dropped from Theorem~\ref{thm:midpoint-disjoint}.
\item \emph{Weighted $\Q$-reducible obstruction ($P3_1 \to p3$, Example~\ref{ex:p31}):} Naive weighted fiber-summing $W(\Gamma) \le \sum_\alpha W(\bar\Gamma_\alpha)$ fails already in dimension $3$ ($8 > 6$), leaving general weighted $\Q$-reducibility open even under $\IHW(<n)$.
\item \emph{Higher-dimensional grid and lift-stabilizer obstructions:} Proposition~\ref{prop:nine-grid} shows that naive nine-grid arguments fail on glued Eisenstein wreaths $C_3 \wr P$ (motivating the $27$-point deep-grid phase average and odd-order double-mark contraction in \cite[Sec.~4.1]{Goel2026Expanded}); two further algebraic obstructions in $16$-dimensional symplectic-type Clifford normalizers and multi-slot quartic tensors are proved in \cite[Sec.~4.2--4.3]{Goel2026Expanded}, alongside a rational Aschbacher/Clifford--Wreath decomposition roadmap for $n \ge 5$ (\cite[App.~B]{Goel2026Expanded}).
\end{itemize}

The sharp $W(\Gamma) = 2^n - 1$ gap observed in the exact $3$D and $4$D censuses (Figure~\ref{fig:bbnwz}) together with the exponential decay of Theorem~\ref{thm:127k} naturally suggest the following conjectures.

\begin{conjecture}[Dimension-Weighted Lebedeva--Petrunin Conjecture]\label{conj:weighted-lp}
For every $n \ge 1$ and every cocompact crystallographic group $\Gamma \curvearrowright \E^n$, the dimension-weighted maximal-subgroup sum satisfies $W(\Gamma) := \sum_{[F] \in \mathcal{M}(\Gamma)} 2^{\dim \Fix_{\E^n}(F)} \le 2^n$.
\end{conjecture}

\begin{conjecture}[Weighted $\Q$-Reducible Closure]\label{conj:weighted-c0}
Although naive weighted fiber-summing $W(\Gamma) \le \sum_\alpha W(\bar\Gamma_\alpha)$ fails on the $3$-dimensional Bieberbach group $P3_1$, every $\Q$-reducible cocompact crystallographic group $\Gamma \curvearrowright \E^n$ satisfies $W(\Gamma) \le 2^n$ whenever $\IHW(<n)$ holds.
\end{conjecture}

\begin{conjecture}[Asymptotic Sub-Ceiling Decay for $\Q$-Irreducible Non-Abelian Space Groups]\label{conj:exp-contraction}
Among non-torsion-free cocompact crystallographic groups $\Gamma \curvearrowright \E^n$ with $\Q$-irreducible non-abelian point group, $\max_{\Gamma} W(\Gamma) / 2^n \to 0$ as $n \to \infty$; in particular, for all sufficiently large $n$, equality $M(\Gamma) = 2^n$ (and even $W(\Gamma) \ge 2^{n-1}$ among non-torsion-free groups) can occur only among abelian or $\Q$-reducible crystallographic groups. By contrast, decay of $W(\Gamma)/2^n$ cannot be universally exponential $c^n$ ($0 < c < 1$) even for $\C$-primitive actions: the imprimitive monomial family $\Z^n \rtimes (C_2^n \rtimes C_n)$ attains $W \ge N \ge 2^n / n$, the $\Q$-primitive cyclotomic family $\Z[\zeta_p] \rtimes D_{2p}$ ($n = p - 1$, $p \ge 5$ prime, with $D_{2p}$ of order $4p$ containing $-I_n$) attains $W \ge N \ge 2^n / (2n + 2)$, and the $\C$-primitive Steinberg family on the root lattice $A_p$ with group $A_p \rtimes (\mathrm{PSL}_2(p) \times \{\pm I_p\})$ ($n = p \ge 13$ prime) attains $W \ge N \ge 2^{n+1} / (n(n^2 - 1))$.
\end{conjecture}

\noindent\begin{minipage}{\linewidth}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.
\end{minipage}

\end{document}